\documentclass[11pt,a4paper]{article}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=25mm,headheight=14pt]{geometry}
\usepackage{xcolor,booktabs}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\usepackage[font=small,labelfont=bf,labelsep=period]{caption}
\definecolor{ink}{gray}{0.08}
\definecolor{mist}{gray}{0.89}
\definecolor{faint}{gray}{0.97}
\usepackage[colorlinks,allcolors=ink,bookmarksnumbered]{hyperref}
\tikzset{
  chart/.style={font=\small,>=Stealth,line width=.55pt},
  block/.style={draw=ink,fill=mist,minimum height=7.3mm,align=center,inner sep=3pt},
  probe/.style={draw=black!75,dashed,fill=white,minimum height=7.3mm,align=center,inner sep=3pt},
  plate/.style={draw=black!75,fill=faint,minimum height=7.3mm,align=center,inner sep=3pt},
  flowarrow/.style={->,draw=ink,line width=.75pt},
  mute/.style={font=\small\sffamily,text=black!85}
}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\FF}{\mathbb F}
\newcommand{\RR}{\mathbb R}
\newcommand{\CC}{\mathbb C}
\newcommand{\N}{\mathbb N}
\newcommand{\ii}{\mathrm i}
\newcommand{\br}{\underline{R}_{\CC}}
\newcommand{\ind}{\mathbf 1}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\smallhead}[1]{\smallskip\noindent\textbf{#1.}\enspace}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\Span}{span}
\DeclareMathOperator{\Mat}{Mat}
\DeclareMathOperator{\Real}{Re}
\allowdisplaybreaks[1]
\newcommand{\PaperTitle}{A Path Expansion for Tensor Rank from All Flattenings and a Quadratic Lower Bound for Qubits}
\hypersetup{pdftitle={\PaperTitle},pdfauthor={YURI ODAGIRI},pdfsubject={Preprint}}
\title{\bfseries\fontsize{15.3}{21}\selectfont
  A Path Expansion for Tensor Rank from All Flattenings\\
  and a Quadratic Lower Bound for Qubits}
\author{\href{https://orcid.org/0009-0001-2250-1784}{YURI ODAGIRI}}
\date{Preprint \enspace$\cdot$\enspace 28 December 2026}

\begin{document}
\maketitle
\vspace{-1em}
\begin{abstract}
If every cut rank is at most $r$, how many product terms suffice
for exact representation or for arbitrarily accurate approximation?
For qubits and $r\ge2$, complex border rank is at most $(12^r-4^r)/32$.
For each $r\ge3$ some integer tensor on $r-2$ qubits has cut ranks
at most $r$ and complex border rank at least
$\lceil(r^2-5r+12)/6\rceil$. Among tensors supported on words of
weight at most three, it maximizes every cut rank simultaneously.

For real or complex tensors of order $d\ge2$ with the same cut
bound $r\ge2$ and singleton ranks at most $\ell\ge2$, put
$t=\min\{d,2r-2\}$ and $A(r)=(3^r-1)/2$. Complex border rank is
at most $\ell^{t-2}A(r)$, complexifying real input. Ordinary rank
over the input field is at most $(d-t+1)\ell^{t-2}A(r)$.
We count paths in products of matrices that commute across
distinct sites. Rank-one coefficients let us expand the two ends
independently. The free-coordinate count used for the lower bound
cannot by itself certify complex border rank greater than $r^2$.
\end{abstract}

\section{From cut ranks to product counts}\label{sec:intro}

A term in a Schmidt decomposition separates two groups of particles.
Within each group the particles may still be entangled. Suppose every
bipartition admits a decomposition with at most $r$ terms. How many
terms suffice if each term must separate \emph{all} the particles?

Let $I=[d]=\{1,\ldots,d\}$, $d\ge1$, and let $X$ be a tensor over $\FF=\RR$ or $\CC$
with finite dimension $n_i$ at site (or slot) $i$. Its entries $X(a)$ have
$0\le a_i<n_i$. A zero dimension gives an empty array. For
$S\subseteq I$, the flattening $X_{[S]}$ has rows indexed by $a_S$,
columns by $a_{S^c}$ and entries $X(a)$. Its rank is the Schmidt
rank across $S\mid S^c$. Include the two trivial cuts.

The ordinary rank $R_{\FF}(X)$ is the least number of products
$a\mapsto\prod_i v_i(a_i)$ over $\FF$ that sum to $X$, with the empty
sum giving zero. Border rank $\underline R_{\FF}(X)\le k$ means
membership in the closure of the set of tensors of rank at most $k$
over the same field, using $\norm{X}_F^2=\sum_a|X(a)|^2$.
Write $X_{\CC}$ for the complexification of real $X$ and take
$X_{\CC}=X$ for complex $X$.

Call the column space of $X_{[\{i\}]}$ the \emph{local support} at
site $i$. One matrix expansion gives both bounds below.
We take a limit for border rank and interpolate for an exact sum.

\begin{theorem}[Path bounds]\label{thm:main}
Suppose $r,\ell\ge2$ are integers, $\rank X_{[S]}\le r$ for all
$S\subseteq I$ and $\rank X_{[\{i\}]}\le\ell$ for every site $i$. Set
\begin{equation}\label{eq:pathbudget}
 t=\min\{d,2r-2\},\qquad A(r)=\frac{3^r-1}{2},\qquad
 P_\ell(r)=\ell^{2r-4}A(r).
\end{equation}
For $d\ge2$ we have
\begin{equation}\label{eq:path}
 \br(X_{\CC})\le \ell^{t-2} A(r)\le P_\ell(r),\qquad
 R_{\FF}(X)\le (d-t+1)\ell^{t-2} A(r).
\end{equation}
For $d=1$ the same bounds hold with the exponent $t-2$ replaced by zero.
In all cases $R_{\FF}(X)\le\ell^{d-1}$.
\end{theorem}

We may take $\ell=r$ or reduce any larger $\ell$ to $r$.
If $d=1$, $r=1$ or $\ell=1$, one product suffices.
The uniform bound satisfies
\[
 2\ell^4 P_\ell(r)=(3\ell^2)^r-\ell^{2r},\qquad
 P_2(r)=\frac{12^r-4^r}{32}.
\]
For fixed $\ell$, the exponential estimate in \cite{prev} has base
$4\ell^2$. The leading term in $P_\ell(r)$ has base $3\ell^2$. For qubits
the uniform bound improves from $8\,960$ to $7\,744$ at $r=5$ and by
a factor between $1\,004.69$ and $1\,004.70$ at $r=32$. The earlier
formula gives a smaller bound at $r=3$. See Section~\ref{sec:threshold}
for the comparison.

What growth in $r$ is necessary if we fix the local support
bound $\ell$? Already with binary sites, a bound that works for
every order must grow at least quadratically.

\begin{theorem}[A lower bound for qubits]\label{thm:qubits}
For each $r\ge3$ there is an integer tensor $X$ on $d=r-2$ binary
sites, positive on words with at most three ones and zero elsewhere,
such that
\[
 \rank (X_{\CC})_{[S]}\le r\quad(S\subseteq I),\qquad
 \br(X_{\CC})\ge Q(r):=\left\lceil\frac{r^2-5r+12}{6}\right\rceil .
\]
The same $X_{\CC}$ attains the largest rank allowed by this support on
every cut. Its maximum cut rank is $\min\{d+2,2^{\lfloor d/2\rfloor}\}$,
equal to $r$ exactly for $d=6$ or $d\ge8$.
\end{theorem}

The Hamming weight counts the ones in a word. A word of weight
at most three has weight at most one on at least one side of each cut.
Thus the $|S|+1$ rows and $|S^c|+1$ columns of weight at most one
cover the support. Section~\ref{sec:qubits} uses free entries on this support
to rule out limits of short product sums at any fixed
$\ell\ge2$. At $r=3$ this gives only $Q(3)=1$. The diagonal example
gives $r$, larger than $Q(r)$ through $r=9$. Among these two bounds
and the full-array count, $Q(r)$ first leads at $r=13$
(Proposition~\ref{prop:comparison}).

How far can this argument go if we change the set of free entries,
or even let all other entries depend on them? It is enough for the
next bound to control the \emph{prefix cuts}, which put the
first $j$ sites of a fixed order on the row side.

\begin{theorem}[Limit of the coordinate count]\label{thm:counting}
Let $n_i\ge1$, $r\ge1$ and $b=\sum_i(n_i-1)$. Among complex arrays
with prefix ranks at most $r$, any set $U$ of more than $1+b r^2$
entries satisfies a common nonzero polynomial relation.
In particular, if every assignment of nonnegative integers on $U$
extends to such an array, then $|U|\le 1+b r^2$ and every integer
$k\ge0$ satisfying $k(b+1)<|U|$ also satisfies $k<r^2$.
\end{theorem}

If each factor has a nonzero first entry, scaling these entries to one
leaves $b$ parameters and one scalar per product. For qubits $b=d$.
Lemma~\ref{lem:support} extends the resulting
relation to all sums of at most $k$ products and their limits.
For any such free set $U$, a lower bound $k+1$ obtained by testing
$k(b+1)<|U|$ cannot exceed $r^2$.
This test places no such bound on border rank itself.
Section~\ref{sec:counting} relates the test to the tensor train dimension formula.

For real input, an order-independent border rank bound requires
complexification even at $r=2$. For $d\ge2$ the real part of
$(e_0+\ii e_1)^{\otimes d}$ has cut ranks at most two and both real ranks
equal to $d$ \cite[Proposition~1.2]{nie}. Both complex ranks are two.
See \cite[Theorem~1.2]{real} for these ranks and the error infimum
at each real rank budget. The $W$ state requires $d$ products even
over $\CC$ for an exact sum (Proposition~\ref{prop:W}).

\subsection{Earlier bounds and the improvement}\label{sec:related}

Grouping sites on each side of a cut shows that ordinary rank at most
$k$ implies all cut ranks are at most $k$. These inequalities persist
under limits since matrix rank constraints are closed.
In the other direction, Florido-Llin\`as et al.\ \cite[Definition~1 and
Sec.~IX]{mps} ask whether border rank can grow with the number of
sites at fixed cut bound. For complex tensors with every cut rank at most $r$,
He \cite[Theorem~1]{he} gives the uniform border bound $r^{2r^2+2r-1}$.
For $d\ge2$ and positive local dimensions, Cala
\cite[Theorem~1]{cala} gives the complex border bound
$B(r)=r^{3(r-1)}r4^{r-1}$ and the complex ordinary bound
$(d(r-1)+1)B(r)$.

We retain the following alternative from an earlier version of this
paper. Its proof appears in Appendices~\ref{sec:commute}--\ref{sec:count}.
Given positive integers $r,\ell$, set $K_\ell^*(1)=1$ and write
\begin{equation}\label{eq:constant}
 D(r)=\binom{2r-2}{r-1},\qquad
 K_\ell^*(r)=\ell^{2r-3}D(r)\quad(r\ge2),\qquad K^*(r)=K_r^*(r).
\end{equation}
\begin{proposition}[Earlier interpolation bound {\cite[Theorem~1.1]{prev}}]\label{prop:old}
Suppose $\rank X_{[S]}\le r$ for every $S\subseteq I$ and
$\rank X_{[\{i\}]}\le\ell$ for every $i\in I$. Then
\begin{equation}\label{eq:main}
 \br(X_{\CC})\le K_\ell^*(r),\qquad
 R_{\FF}(X)\le \min\{\ell^{d-1},\,d K_\ell^*(r)\}.
\end{equation}
For $r,\ell\ge2$ and $t=\min\{d,2r-2\}$ we also have
\begin{equation}\label{eq:order}
 R_{\FF}(X)\le(d-t+1)\ell^{t-1}
 \begin{cases}
 D(r)/2 & r\ge3,\\
 D(r) & r=2.
 \end{cases}
\end{equation}
\end{proposition}

We may take $\ell=r$. For any $\ell$ we have $K_\ell^*(r)\le(4\ell^2)^{r-1}$.
For example, local supports of dimension at most two give a border
bound of $16^{r-1}$ without symmetry assumptions.

For $d,r,\ell\ge2$, \eqref{eq:order} improves on $dK_\ell^*(r)$.
When $d\ge2r-2$ and $r\ge3$ it gives $(d-2r+3)K_\ell^*(r)/2$.
For $d\le2r-2$ the elementary bound $\ell^{d-1}$ is at least as good
as \eqref{eq:order}, since $t=d$.

For $r\ge2$, inserting $D(r)\le4^{r-1}$ in \eqref{eq:constant} gives
\begin{equation}\label{eq:comparison}
 r^{r+1}K^*(r)\le B(r).
\end{equation}
Table~\ref{tbl:constants} compares four upper bounds at small $r$,
using $\ell=r$ for $K^*$ and $P$. For qubits we may take $\ell=2$
instead. At $r=4$ this gives $K_2^*(4)=P_2(4)=640$
(Table~\ref{tab:qubits}). The dimension count in
Proposition~\ref{prop:dimension} gives a separate example. Some
five-qubit tensors have all cut ranks at most four and complex border
rank at least six.

\begin{table}[!ht]
\centering
\caption{Bounds on complex border rank, uniform in the order.
The first four rows give upper bounds using only the cut bound $r$.
The last row uses real
$r\times r\times r$ examples after complexification, by parameter
counting for $r=2,4,5$ (Proposition~\ref{prop:dimension}) and a Koszul
flattening for $r=3$ (Proposition~\ref{prop:koszul}).}
\label{tbl:constants}
\smallskip
\begin{tabular*}{.96\linewidth}{@{\extracolsep{\fill}}lrrrr@{}}
\toprule
Cut bound $r$ &2 &3&4&5\\
\midrule
He \cite[Theorem~1]{he} &$2^{11}$ &$3^{23}$ &$4^{39}$ &$5^{59}$\\
Cala \cite[Theorem~1]{cala}, $B(r)$ &64 &34\,992&67\,108\,864&312\,500\,000\,000\\
Interpolation $K^*(r)$ &4 &162&20\,480&5\,468\,750\\
Paths $P_r(r)$ &4 &117&10\,240&1\,890\,625\\
\midrule
Lower bound from examples &2 &5&7&10\\
\bottomrule
\end{tabular*}
\end{table}

At $r=2$ the sharp complex border bound of two is known from
Landsberg and Manivel \cite[Theorem~5.1]{lm}. See also Raicu
\cite[Corollary~4.2]{raicu} on the ideal, Ballico and Bernardi
\cite[Corollary~1]{bb} on ordinary ranks, and \cite[Theorem~1.3]{spectrum}
on the rank spectrum over infinite fields with $n_i\ge2$.
For symmetric qubit states, Marconi and Imai \cite[Result~3]{mi}
identify the symmetric border rank with the Schmidt rank of
an associated bipartite state.

Nie \cite[Theorem~1.1]{nie} gives a two-sided comparison for nonzero
tensors at bounded cut rank. The largest $m$ for which $W_m$ is
an exact local restriction estimates complex rank within factors
depending only on $r$. Real border rank has an analogous comparison
with the real-part family above, and real rank uses the sum of the
two lengths. For the real-part family one can allow a joint contraction
on up to $r-1$ discarded sites. Thus linear growth in $d$ for
ordinary rank over either field was already known.

\subsection{The proof in outline}\label{sec:guide}

He \cite[Secs.~1.1--1.2]{he}, Cala \cite[Sec.~2]{cala} and Nie
\cite[Lemma~2.1]{nie} use the same invertible minor across different
cuts to obtain a matrix product. Matrices from different sites commute.

One site may offer two noncommuting choices. He bounds the number of
such sites by $r^2-1$ and Cala by $r-1$. Expanding these sites in
local coordinates can cost a factor of $r$ per site.

We keep the two sides of the minor separate. In
Sections~\ref{sec:pivot} and~\ref{sec:matrix} they provide a row and
a column. Between them is a product of $q$ by $q$ matrices, where
$q$ is the maximum cut rank. Section~\ref{sec:paths} splits this
product into smaller blocks until each matrix is scalar plus a
strictly upper triangular matrix. For a path of $h$ steps in this common
flag the finite difference in \eqref{eq:rays} contains $2^h$ products,
one per subset of steps. At a common nonzero parameter, summing these
counts over all increasing paths gives $A(q)$. Exact coefficient
recovery uses interpolation.
Each path carries a rank-one coefficient, so we can expand the two
boundary functions independently. Section~\ref{sec:pathreal} handles
the additional case of a real operator with no real eigenvalue.

The alternative proof uses an extra cut to bound the dimension of
the common matrix space by $q$. Two noncommuting choices give
linear functionals that reduce this dimension. Cala uses a degree
cutoff of $s-1$ in a local algebra of dimension $s$. For a component
with $M$ active sites, Nie \cite[Lemma~4.1]{nie} obtains ordinary bounds
$D(r)(M+1)$ over $\CC$ and $D(r)((2r-1)M+1)$ over $\RR$.
Appendix~\ref{sec:count} combines conjugate components and the
dimension drops to obtain \eqref{eq:order}.

Sections~\ref{sec:lower} and~\ref{sec:counting} count parameters twice,
first for product sums and then for tensors of bounded prefix ranks.
Section~\ref{sec:metric} applies both upper bounds to one common
approximant within the input supports.

\section{Preserving a maximum cut rank by contraction}\label{sec:pivot}

The proof of Theorem~\ref{thm:main} moves sites between the
two sides of a cut. To illustrate why this matters, take two Bell
pairs \cite[Sec.~1]{sim}. In four binary sites put $X(a)=\tfrac12$
if $a_1=a_2$ and $a_3=a_4$, and zero otherwise. The three nontrivial
prefix cuts have ranks $2,1,2$. The cut $\{1,3\}\mid\{2,4\}$ gives
$\tfrac12 I_4$.

\smallhead{Local supports}
Let $q$ be the maximum flattening rank. Local linear maps multiply
each flattening on the left and right, and send products to products.
Hence they preserve upper bounds on cut ranks and ordinary rank,
and by continuity also on border rank.

Project at each site onto the column space of its singleton flattening.
Each projection fixes $X$. Factoring the projections through their
images compresses the local dimensions to at most $\min\{q,\ell\}$,
with recovery by local maps. Thus the maximum cut rank stays $q$.
Fixing all but one index of this compressed tensor and using the
remaining fiber as a vector gives the bound $\ell^{d-1}$ in
Theorem~\ref{thm:main} and \eqref{eq:main}. For $q\le1$ the compressed array is empty or has
just one entry, so one product suffices. We now assume $q\ge2$ and
use the compressed array, still denoted by $X$. This forces $d\ge2$
and positive compressed dimensions, as the pivot below will also show.

A \emph{probe} $w_i$ is a linear functional at site $i$. To
contract on $B\subseteq I$, sum over $a_B$ with weight
$\prod_{i\in B} w_i(a_i)$. In particular, $\delta_b$ selects the
index $b$. The next lemma uses only a single cut.

\begin{lemma}[A small pivot]\label{lem:pivot}
Let $s\ge1$ be an integer. If a cut $S_0\mid S_0^c$ has rank at least $s$, there
are sets $P\subseteq S_0$, $Q\subseteq S_0^c$ of at most $s-1$ sites each and probes $w$ on
$G=I\setminus(P\cup Q)$ such that contraction on $G$ gives a matrix
$T(w)$ across $P\mid Q$ with a nonsingular $s\times s$ minor.
\end{lemma}

We will use $s=q$. In Figure~\ref{fig:contraction}, follow $P$ and $Q$
down to the rows and columns of the minor $C$. We will vary the probes
on the dashed blocks in Section~\ref{sec:matrix}.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[chart]
  \node[mute] at (3.65,0.97) {row sites $S_0$};
  \node[mute] at (8.05,0.97) {column sites $S_0^c$};
  \node[block,minimum width=16mm] (p) at (2.6,.24) {$P$};
  \node[probe,minimum width=20mm] (a) at (4.59,.24) {$S_0\setminus P$};
  \node[probe,minimum width=20mm] (b) at (7.11,.24) {$S_0^c\setminus Q$};
  \node[block,minimum width=16mm] (q) at (9.1,.24) {$Q$};
  \draw[black!80,line width=.8pt] (5.85,.79)--(5.85,-.30);
  \node[anchor=east,mute] at (1.55,.24) {start};
  \node[anchor=west] at (10.18,.24) {$\rank X_{[S_0]}=q$};
  \node[block,minimum width=16mm] (p2) at (2.6,-1.83) {$P$};
  \node[block,minimum width=16mm] (q2) at (9.1,-1.83) {$Q$};
  \draw[flowarrow] (p)--(p2);
  \draw[flowarrow] (q)--(q2);
  \draw[dashed] (a.south)--++(0,-.50) -| (b.south);
  \node[fill=white,inner sep=1pt] at (5.85,-.62) {$G$};
  \node[anchor=east,mute] at (1.55,-1.83) {pivot};
  \node[anchor=west] at (10.18,-1.83) {$\det C\ne0$};
  \node[plate,minimum width=35mm] (c) at (5.85,-1.83) {$C=T(w)_{u,v}$};
  \draw[ink] (p2.east)--(c.west) (c.east)--(q2.west);
  \draw[flowarrow] (5.85,-.84)--node[right=2pt]{contract with $w$}(c);
  \node[below=1pt of p2] {$u_1,\ldots,u_q$};
  \node[below=1pt of q2] {$v_1,\ldots,v_q$};
\end{tikzpicture}
\caption{Preserving a maximum rank $q\ge2$. The vertical bar separates
the two sides of the original cut. The outer arrows retain the solid
blocks. Contract the dashed blocks, then select rows $u$ and columns
$v$ of the contracted matrix to obtain its invertible $q\times q$ minor $C$.}
\label{fig:contraction}
\end{figure}

\begin{proof}
We follow the weighted contraction argument in the Lean proof
of \cite[Lemma~2.1]{sim}. For other proofs of the contraction
step see \cite[Lemma~1]{he} and \cite[Lemma~3]{cala}.
For earlier contraction and reconstruction by minors
see \cite[Lemma~4.4 and proof of Lemma~5.7]{dk}.

Consider an $s$-dimensional space $W$ of arrays on one side $S$ of a cut.
Give distinct integer weights $\omega(a)=\sum_i\omega_i(a_i)$ to the
indices by mixed radix notation, with nonnegative coordinate weights.
There are at least $s$ indices that occur as the least-weight nonzero
entry of some member of $W$. Indeed, restriction to all such indices
is injective on $W$. Select $s$ of these indices as a set $D_0$.
For each $b\in D_0$ take a witness $Y_b\in W$ with $Y_b(b)=1$ and
$Y_b(a)=0$ at smaller weights.

We can distinguish the indices of $D_0$ using at most $s-1$ coordinates. Add the
indices one by one. If a new index agrees on the coordinates chosen
so far with an earlier index, that earlier index is unique. Add one
coordinate separating the two.

Write $P\subseteq S$ for the retained coordinates and $B=S\setminus P$.
On $B$ use the probes $w_i(c)=\tau^{\omega_i(c)}$.
For $\tau\ne0$ the contracted vectors form a matrix with rows $a_P$ and
columns $b$ for $a,b\in D_0$.

Multiply row $a_P$ by $\tau^{\sum_{i\in P}\omega_i(a_i)}$ and column $b$
by $\tau^{-\omega(b)}$. The scaled entries are
\[
 \sum_{c:\ c_P=a_P,\;Y_b(c)\ne0}
        \tau^{\omega(c)-\omega(b)}Y_b(c).
\]
All exponents are nonnegative. An exponent zero requires $c=b$, so
also $a=b$ by the distinguishing property. Thus the matrix extends to
the identity at zero. For some nonzero $\tau$ its determinant is nonzero.
The contracted vectors are independent and the contraction is injective
on $W$.

Take a nonsingular minor of size $s$ across the given cut. Apply
the construction to the span of its $s$ selected columns, taken in
full. They stay independent, so select $s$ rows on the retained
coordinates. Transpose, repeat with these rows on the other side,
then transpose back to get the required minor.
\end{proof}

\section{A matrix product with two boundary functions}\label{sec:matrix}

We vary the cut as in He \cite[Sec.~1.1, (4)]{he},
Cala \cite[Sec.~2]{cala} and Nie \cite[Lemma~2.1]{nie}.
For related arguments at cut rank two, in tensor-train ordering and
for small errors, see \cite[Theorem~2.1 and Lemma~2.3]{spectrum},
\cite[Lemmas~4.1 and 4.4]{tt} and \cite[Secs.~4--5]{sim}.

Fix the data of Lemma~\ref{lem:pivot} with $s=q$. For probes $z$ on
$G$, use $u,v$ to select the pivot rows and columns of $T(z)$. Write
\[
 C=T(w)_{u,v},\qquad F(z)=T(z)_{u,v}\,C^{-1},\qquad F(w)=I_q.
\]

\subsection{One pivot across many cuts}\label{sec:schur}

Split $G=G_1\sqcup G_2$. For probes $z$ write $z^{G_1}$ for the family
equal to $z$ on $G_1$ and to $w$ elsewhere in $G$, and define $z^{G_2}$
similarly. We claim that for any row $p$ and column $c$,
\begin{equation}\label{eq:pivot}
  T(z)_{p,c}=T(z^{G_1})_{p,v}\,C^{-1}\,T(z^{G_2})_{u,c}.
\end{equation}
On the cut $(P\cup G_1)\mid(Q\cup G_2)$ add one row and one column
to the pivot block to form the following $(q+1)\times(q+1)$ matrix
\begin{equation}\label{eq:block}
 \begin{array}{c|cc}
  &\multicolumn{2}{c}{\text{columns on }Q\cup G_2}\\
  \text{rows on }P\cup G_1 & (v,w_{G_2})&(c,z_{G_2})\\ \hline
 (u,w_{G_1})&C&T(z^{G_2})_{u,c}\\
 (p,z_{G_1})&T(z^{G_1})_{p,v}&T(z)_{p,c}
 \end{array}
\end{equation}
where indices on $P,Q$ specify coordinate probes. The upper left
block stays equal to $C$ for every split since it uses $w$ on all
of $G$. Each entry is
obtained by applying a row probe and a column probe to the flattening.
The matrix is a left and right multiple of that flattening, so its
rank is at most $q$. Its determinant vanishes, and the Schur complement formula gives
\[
 0=\det C\left(T(z)_{p,c}-T(z^{G_1})_{p,v}\,C^{-1}\,T(z^{G_2})_{u,c}\right).
\]
This proves \eqref{eq:pivot} since $\det C\ne0$.

Taking the rows and columns of the pivot and multiplying on the right
by $C^{-1}$ gives
\begin{equation}\label{eq:split}
 F(z)=F(z^{G_1})F(z^{G_2})=F(z^{G_2})F(z^{G_1}).
\end{equation}
For the second equality apply the same argument with $G_1,G_2$ exchanged.
For $i\in G$ let $M_{i,b}$ be $F$ with only $w_i$ replaced by
$\delta_b$. Iterating \eqref{eq:split} gives
\begin{equation}\label{eq:product}
 F(\delta_{a_G})=\prod_{i\in G} M_{i,a_i},\qquad
 M_{i,b}M_{j,c}=M_{j,c}M_{i,b}\quad(i\ne j).
\end{equation}
The commutation follows by changing just two probes and separating
their factors in both orders. Empty products mean the identity.
\subsection{The two ends of the product}
To recover an arbitrary entry, use \eqref{eq:pivot} with $G_1=G$
to write $T(z)_{u,c}=F(z)T(w)_{u,c}$. Substituting this column in
\eqref{eq:pivot} for $G_1=\varnothing$, and taking $z=\delta_{a_G}$, gives
\begin{equation}\label{eq:readout}
 X(a)=T(w)_{a_P,v}\,C^{-1}\, F(\delta_{a_G})\, T(w)_{u,a_Q}.
\end{equation}

Set $S=P\cup Q$, $p=|S|$ and $M=|G|=d-p$. The invertible pivot
needs $q\ge2$ distinct rows on $P$ and as many distinct columns on
$Q$. An empty side would give only one index. Both sets are therefore
nonempty and $2\le p\le2(q-1)$.

The point of \eqref{eq:readout} is that if the middle factor is a
fixed rank-one matrix $xy^\mathsf T$ times a product on $G$, the ends
give two scalar functions, one on $P$ and one on $Q$. Fixing all but
one index on each side costs at most
\begin{equation}\label{eq:ends}
 \ell^{|P|-1}\ell^{|Q|-1}=\ell^{p-2}
\end{equation}
products. We next construct an expansion with precisely this property.

\section{Counting paths in a matrix product}\label{sec:paths}

Consider any family $T_i(a_i)$ of $q$ by $q$ matrices, with $M$
sites and finitely many choices per site. Assume only commutation
across distinct sites as in \eqref{eq:product}. Write $B(\alpha)$, $\alpha=(a_i)_i$, for
the product. For $h\ge0$ let
\begin{equation}\label{eq:rays}
 g_h(z,\alpha)=\sum_{D\subseteq[h]}(-1)^{h-|D|}
    \prod_i\left(c_i(a_i)+z\sum_{j\in D} b_{ij}(a_i)\right).
\end{equation}
For $h=0$ this is just the product of the $c_i$.

\begin{theorem}[Matrix expansion]\label{thm:matrix}
Over $\CC$ the product $B(\alpha)$ is a sum of terms
\[
 xy^{\mathsf T}[z^h]g_h(z,\alpha)
\]
with $h\ge0$, vectors $x,y$ and scalar functions $c_i,b_{ij}$
chosen separately for each term. We include zero among rank-one
coefficients. Terms of order $h$ have weight $2^h$ each, and the
total weight is at most $A(q)$. Every $g_h$ is divisible by $z^h$.
Consequently $B$ is a pointwise limit of sums of at most $A(q)$
products $\prod_i f_i(a_i)$ with rank-one matrix coefficients.
An exact sum uses at most $(M+1)A(q)$ products of this form.
\end{theorem}

The proof uses no bound on the dimension of the span of the choices.
A splitting respected by all but one site gives
an induction on $q$. In its absence the matrices have a common flag
and we can count paths directly. We begin with the latter calculation.

\subsection{Two finite differences}

For a finite set $S$, write
$\Delta_S f=\sum_{U\subseteq S}(-1)^{|S|-|U|}f(U)$.
If the $N_i$ for $i\in S$ commute and $k\le |S|$, then
\begin{equation}\label{eq:polar}
 \Delta_S\left(U\mapsto\Big(\sum_{i\in U}N_i\Big)^k\right)
 =\begin{cases}
     k!\prod_{i\in S}N_i & k=|S|,\\
     0 & k<|S|.
   \end{cases}
\end{equation}
Indeed removing one index from $S$ replaces the power by the
difference with and without that summand. The binomial theorem leaves
degrees at most $k-1$ in the remaining sum, with leading coefficient
$k$ times the removed matrix when $k>0$. Induction proves the formula,
starting with the empty set and the zeroth power.

Suppress the choices $a_i$. For $|S|=k\le h$, apply
\eqref{eq:polar} twice to
$(\sum_{i\in U,j\in D}b_{ij})^k$, once in $U\subseteq S$ and once
in $D\subseteq[h]$. The differences commute. Dividing by $k!$ gives
\[
 \Delta_{[h]}\left(D\mapsto\prod_{i\in S}\sum_{j\in D} b_{ij}\right)
 =
 \begin{cases}
 \Delta_S\left(U\mapsto\prod_{j=1}^h\sum_{i\in U} b_{ij}\right) & k=h,\\
 0 & k<h .
 \end{cases}
\]
After expanding \eqref{eq:rays}, multiply this identity by
$\prod_{i\notin S}c_i$ and sum over the $k$-subsets $S$ of sites.
The result is $[z^k]g_h$, proving divisibility and giving the
coefficient in degree $h$.

\begin{lemma}[Paths on a common flag]\label{lem:paths}
Suppose $T_i(a_i)=c_i(a_i)I+N_i(a_i)$ with all $N_i(a_i)$ strictly
upper triangular in one basis. Over either field the expansion in
Theorem~\ref{thm:matrix} uses at most $\binom{q}{h+1}$ terms of
order $h$ for each $h\ge0$.
\end{lemma}
\begin{proof}
Expand the product by the set $S$ of sites contributing an $N_i$.
For $|S|=h$, \eqref{eq:polar} replaces $\prod_{i\in S} N_i$ by
$1/h!$ times the difference of the powers of $N=\sum_{i\in U}N_i$.
For this step just one choice from each site is present, so commutation
suffices. For a strictly upper triangular $N$,
\[
 N^h=\sum_{j_0<\cdots<j_h}
      E_{j_0j_h}\prod_{v=1}^h N_{j_{v-1},j_v}.
\]
Here $E_{ab}$ is a matrix unit. Equivalently, split off the last
basis vector. Paths avoiding it contribute the power on the first
$q-1$ vectors. For $h>0$ those ending there use the $(h-1)$st power
on that subspace and one last column. At $h=0$ we just add a diagonal
unit. This yields the stated count by Pascal's rule, including zero
when $h\ge q$.

For a fixed path take $b_{iv}=(N_i)_{j_{v-1},j_v}$. The second
difference identity now gives \eqref{eq:rays} with coefficient
matrix $E_{j_0j_h}/h!$. We used commutation before expanding paths.
There is no need for a single path to be invariant under reordering
the sites. Figure~\ref{fig:walk} illustrates the two operations.
Changing the basis preserves the rank-one form. The total weight is
\begin{equation}\label{eq:pathsum}
 \sum_{h=0}^{q-1}2^h\binom{q}{h+1}=\frac{3^q-1}{2}=A(q)
\end{equation}
by expanding $(1+2)^q$.
\end{proof}

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[chart,x=1cm,y=1cm]
\node[mute] at (2.3,1.15) {One path in a power};
\foreach \j in {1,2,3,4} {
 \node[draw,circle,fill=faint,minimum size=6mm,inner sep=1pt] (j\j) at ({1.44*(\j-1)},0) {$\j$};
}
\draw[flowarrow] (j1) -- node[above] {$N_{12}$} (j2);
\draw[flowarrow] (j2) to[bend left=30] node[above] {$N_{24}$} (j4);
\node at (2.25,-.88) {$E_{14}\,N_{12}N_{24}$};
\draw[flowarrow] (5.12,0) -- (6.36,0);
\node[mute] at (10.05,1.15) {Four directions for this path};
\node[block,minimum width=3.5cm] at (8.15,.42) {$+\,(b_{i1}+b_{i2})$};
\node[probe,minimum width=3.5cm] at (11.94,.42) {$-\,b_{i1}$};
\node[probe,minimum width=3.5cm] at (8.15,-.42) {$-\,b_{i2}$};
\node[block,minimum width=3.5cm] at (11.94,-.42) {$+\,0$};
\end{tikzpicture}
\caption{A path with two steps, shown for $q=4$. In the right panel the
leading sign weights the \emph{whole} product in \eqref{eq:rays}.
The expression after the sign is the slope at site $i$, with
$b_{i1}=(N_i)_{12}$ and $b_{i2}=(N_i)_{24}$. The zero slope contributes
the constant product in the limit formula.}
\label{fig:walk}
\end{figure}

\subsection{Obtaining the flag}

Let $\mathcal C_i$ consist of the operators commuting with every
choice away from site $i$. This unital algebra contains the choices
of site $i$ and is closed under inversion of nonsingular elements.

\begin{lemma}[Common flag]\label{lem:flag}
Suppose every singular element of each $\mathcal C_i$ is nilpotent.
If every choice has an eigenvalue in the field, the hypothesis of
Lemma~\ref{lem:paths} holds.
\end{lemma}
\begin{proof}
Subtract a scalar eigenvalue from each choice to obtain a singular
$N_i(b)$. The algebras $\mathcal C_i$ are unchanged. The singular
elements of each form a two-sided ideal. Multiplication on either
side preserves singularity. If singular $D,E$ had an invertible sum
with inverse $R$, then $RD$ would be nilpotent. Hence
$I-RD=RE$ would be invertible, a contradiction.

Take a nonzero subspace $U$ invariant under all the $N_i(b)$ and
choose a maximal proper common invariant subspace $W$ in $U$. Fix
$i$ and enlarge $W$ to a maximal proper subspace $Z$ of $U$
invariant under the $i$th site alone. Let $\mathcal B$ consist of the
members of $\mathcal C_i$ preserving $U,Z$, and let $\mathcal J$
be its singular ideal. For $x\in U\setminus Z$, the space
$Z+\mathcal Bx$ equals $U$ by maximality. But $Z+\mathcal Jx$
does not contain $x$. Indeed $x-Dx\in Z$ with $D\in\mathcal J$
would imply $x-D^n x\in Z$ for all $n$ and hence $x\in Z$.
By maximality again $Z+\mathcal Jx=Z$. Since each $N_i(b)$
belongs to $\mathcal J$, it sends $U$ into $Z$.

The sum of $W$ and all $N_i(b)U$ is therefore proper in $U$.
It is invariant under the other sites by commutation and under
site $i$ by construction. Maximality of $W$ puts every $N_i(b)U$
inside $W$. This works for each $i$ with the same $W$. Enlarge $W$
to a hyperplane of $U$ and repeat inside that hyperplane. The
resulting flag gives the required basis.
\end{proof}

\subsection{Splitting at one site}

Fix one of two forms of expansion. In the coefficient expansion of
Theorem~\ref{thm:matrix}, assign a fixed nonnegative integer weight
$w_h$ to each term of order $h$. In an exact sum of products
$\prod_i f_i(a_i)$ with rank-one coefficients, give each term weight one.

\begin{lemma}[Two blocks]\label{lem:blocks}
Suppose some $\mathcal C_i$ contains a singular operator that is
not nilpotent. There is a splitting into two positive dimensions
$a,b$ with $a+b=q$. Suppose every product of size $s<q$ on at
most $M$ sites with commutation across distinct sites admits the
chosen expansion of total weight at most $H(s)$. Then $B(\alpha)$
admits such an expansion of total weight at most
\begin{equation}\label{eq:blockcost}
 H(a)+H(b)+2bH(a).
\end{equation}
\end{lemma}
\begin{proof}
For such an operator $D$, take the kernel and image of $D^n$ for
$n$ large enough that both have stabilized. They are complementary
since $\ker D^{2n}=\ker D^n$, and both are nonzero. The other sites
preserve them. Write the choice at site $i$ as $(B_{uv})$ in this
splitting, and write the product on all remaining sites as
$\operatorname{diag}(U,V)$. Then
\[
 B(\alpha)=
 \begin{pmatrix} B_{11}U & B_{12}V\\ B_{21}U & B_{22}V\end{pmatrix},
 \qquad B_{12}V=U B_{12}.
\]
The diagonal blocks of each site-$i$ choice commute with all the
other choices restricted to the corresponding block. Therefore
the diagonal products have combined weight at most $H(a)+H(b)$.

Both off-diagonal blocks can use the expansion of $U$, as shown in
Figure~\ref{fig:blocks}. For each rank-one coefficient $xy^\mathsf T$
in that expansion, write $B_{21}x$ in $b$ coordinates for the lower
left block and $y^\mathsf T B_{12}$ in $b$ coordinates for the upper
right. Each coordinate is a function of the missing site alone.
Insert it as a constant factor in \eqref{eq:rays} or in an exact
product. Each copy has the same weight, since insertion leaves
$h$ unchanged in the coefficient expansion. Extending by zero
preserves rank at most one.
\end{proof}

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[chart]
\node[block,minimum width=2.4cm] (a) at (0,0) {$B_{11}U$};
\node[probe,minimum width=2.4cm] (b) at (2.6,0) {$U B_{12}$};
\node[probe,minimum width=2.4cm] (c) at (0,-.91) {$B_{21}U$};
\node[block,minimum width=2.4cm] (d) at (2.6,-.91) {$B_{22}V$};
\node[plate,minimum width=2.2cm] (u) at (6.3,-.455) {$xy^\mathsf T$ in $U$};
\node[probe,minimum width=2.95cm] (v) at (10.4,.16) {$x(y^\mathsf T B_{12})$};
\node[probe,minimum width=2.95cm] (w) at (10.4,-1.07) {$(B_{21}x)y^\mathsf T$};
\draw[flowarrow] (u.east) -- (v.west);
\draw[flowarrow] (u.east) -- (w.west);
\node[mute] at (1.3,-1.73) {Two smaller diagonal products};
\node[mute] at (9.0,-1.93) {$b$ coordinates on each branch};
\end{tikzpicture}
\caption{The dashed blocks use a single expansion on the $a$-dimensional
space with site $i$ omitted. Both arrows restore the missing choice.
Each of the two resulting vectors of length $b$ contributes at most
$b$ terms per original coefficient.}
\label{fig:blocks}
\end{figure}

\begin{proof}[Proof of Theorem~\ref{thm:matrix}]
Induct on $q$. If a split is available, apply Lemma~\ref{lem:blocks}
with $w_h=2^h$ and $H=A$. The bound follows from $A(b)\ge b$ and
\[
 A(a+b)=A(a)+A(b)+2A(a)A(b).
\]
Otherwise Lemmas~\ref{lem:flag} and~\ref{lem:paths} apply, as
every complex matrix of positive size has an eigenvalue. This
includes $q=1$. Divisibility in \eqref{eq:rays} gives
\begin{equation}\label{eq:pathlimit}
 [z^h]g_h(z,\alpha)=\lim_{\tau\to0}\tau^{-h}g_h(\tau,\alpha).
\end{equation}
The quotient extends polynomially to zero. Use a common nonzero
$\tau$ for all terms. For an exact sum, each product in
\eqref{eq:rays} has degree at most $M$, so its coefficient is a
linear combination of evaluations at $0,\ldots,M$. This interpolation
step works over either field when the data are in that field.
\end{proof}

\section{Ordinary rank and comparison of the bounds}\label{sec:pathreal}

For real matrices we can repeat the split and flag arguments until
a real choice has no real eigenvalue. In this case we remove its site
and make all remaining choices complex linear on a space of half the
dimension. The bound $A(q)$ will cover the return to real scalars.

\begin{lemma}[A complex structure]\label{lem:structure}
Suppose every singular member of $\mathcal C_i$ is nilpotent and
$D\in\mathcal C_i$ has no real eigenvalue. Then $\mathcal C_i$
contains a real operator $J$ with $J^2=-I$.
\end{lemma}
\begin{proof}
Every nonconstant divisor $p$ of the real minimal polynomial $\mu$
of $D$ has singular $p(D)$. Otherwise $\mu/p$ would annihilate $D$.
Choose a complex root $u+\ii v$ of $\mu$. The preceding observation
rules out $v=0$. Thus $(X-u)^2+v^2$ divides $\mu$, and for
$H=(D-uI)/v$ the operator $H^2+I$ is singular and hence nilpotent.
Replace $H$ repeatedly by $H'=H(3I+H^2)/2$. The identity
\[
 (H')^2+I=(H^2+I)^2(4I+H^2)/4
\]
squares the error up to a commuting factor. It therefore vanishes
after finitely many steps. Each iterate belongs to $\mathcal C_i$.
\end{proof}

\smallhead{Sampling a real curve}
We give a recursive version of the matching step in
\cite[Lemma~4.1]{nie}.

\begin{lemma}[Matching at a nonreal point]\label{lem:lift}
For $p\in\CC[\tau]$ and $s\ge1$ there exists $f\in\CC[Z]$ of degree at
most $2s-1$, real-valued on the real axis, such that
$f(\ii+\tau)\equiv p(\tau)\pmod{\tau^s}$.
\end{lemma}
\begin{proof}
Start with $f_0=0$. If $f_j(\ii+\tau)-p(\tau)=\tau^j e(\tau)$, put
\[
 f_{j+1}(Z)=f_j(Z)+(a+bZ)(Z^2+1)^j,\qquad
 a+\ii b=-e(0)/(2\ii)^j,\quad a,b\in\RR.
\]
Since $(\ii+\tau)^2+1=\tau(2\ii+\tau)$, the correction cancels the error
in degree $j$ and leaves all lower degrees unchanged. It is real
on the real axis and has degree at most $2j+1$. Take $f=f_s$.
\end{proof}

\begin{proposition}[Real products]\label{prop:realpath}
For real matrices commuting across distinct sites, $B(\alpha)$ is a sum of at
most $(M+1)A(q)$ products of real functions with real rank-one coefficients.
\end{proposition}
\begin{proof}
Induct on $q$ for at most $M$ sites. For a split apply
Lemma~\ref{lem:blocks} with unit weights and $H(s)=(M+1)A(s)$.
If there is
no split and all choices have real eigenvalues, apply the flag
argument and interpolate over $\RR$.

Otherwise take a choice at site $i$ without a real eigenvalue and
apply Lemma~\ref{lem:structure}. Define
$(u+\ii v)x=ux+vJx$. This makes the real space into a complex one
of dimension $a=q/2$. Every other site commutes with $J$. Omit $i$
and expand the other sites over $\CC$ by Theorem~\ref{thm:matrix}.

In each product in \eqref{eq:rays}, match the affine factors at
$\ii$ through order $h$ by Lemma~\ref{lem:lift} with $s=h+1$.
The product of the matching polynomials has degree at most $(2h+1)(M-1)$.
Lagrange interpolation at successive integers starting at zero recovers
its Taylor coefficient at $\ii$ using at most
$(2h+1)(M-1)+1\le(M+1)(2h+1)$ samples. Each is a product of real
functions, with complex multipliers absorbed into the coefficient matrix.

To account for the factor $2h+1$ in the sample bound, we weight the
terms by order. For $h>0$ we may omit $D=\varnothing$ here, since the
constant product contributes nothing to the exact coefficient of degree $h$.
Thus each term has weight $w_0=1$ or $w_h=(2^h-1)(2h+1)$ for $h>0$.
The total weight at size $a$ is bounded by
\[
 A_w(a)=
 \begin{cases}
  \displaystyle\sum_{h=0}^{a-1}\binom a{h+1}w_h & a\le4,\\
  (2a-1)A(a)& a\ge5.
 \end{cases}
\]
Indeed the flag case follows from Lemma~\ref{lem:paths} and
\eqref{eq:pathsum}. For a split use \eqref{eq:blockcost} with
$H=A_w$. At total sizes up to four, substitute
$(A_w(1),A_w(2),A_w(3),A_w(4))=(1,5,27,131)$. At larger sizes
bound both weights by $A$ times the common factor $2a-1$
and use the split inequality for $A$.

For a complex linear functional $\varphi$, a complex rank-one operator $x\varphi$ acts on the real space as
$x\,\Real\varphi+(Jx)\,\operatorname{Im}\varphi$. To restore
site $i$, multiply on the left by its real choice and expand each
resulting column in $2a$ real coordinates. This gives at most
$(M+1)4aA_w(a)$ real products. For $a=1,2,3,4$ compare $4aA_w(a)$ directly with $A(2a)$.
For $a\ge5$ use
\[
 4a(2a-1)\le 3^a+1,\qquad A(2a)=(3^a+1)A(a).
\]
The inequality holds at five and follows at $a+1$ by multiplying
the preceding inequality by three and using
$4(a+1)(2a+1)+2\le12a(2a-1)$. Thus $4aA_w(a)\le A(2a)$ throughout.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Section~\ref{sec:pivot} covers maximum cut rank $q\le1$ and gives
the direct bound $\ell^{d-1}$. For the complex border assertion,
complexify real input first. All required minors still vanish.
Apply Theorem~\ref{thm:matrix} to \eqref{eq:product}, and for real
ordinary rank use Proposition~\ref{prop:realpath}. By \eqref{eq:readout}
and \eqref{eq:ends} every product costs at most $\ell^{p-2}$ full
products. The same expansion works for each approximant in
\eqref{eq:pathlimit}, with entrywise convergence giving convergence
in Frobenius norm. Restoring the local supports preserves the bounds.
We obtain
\[
 \br(X_{\CC})\le \ell^{p-2} A(q),\qquad
 R_{\FF}(X)\le (d-p+1)\ell^{p-2} A(q),
\]
using the pivot over the appropriate field in each case.
Now $q\le r$ and $2\le p\le t$. For $2\le p<d$,
$d-p+1\le\ell(d-p)$. Thus both bounds are nondecreasing in $p$,
which proves \eqref{eq:path}.
\end{proof}

\subsection{When does the path count improve the bound?}\label{sec:threshold}

\begin{proposition}[Comparison of formulas]\label{prop:threshold}
For $d,r,\ell\ge2$, the uniform path bound $P_\ell(r)$ is smaller
than $K_\ell^*(r)$ precisely if $\ell\ge3$ or $r\ge5$. They agree
at $\ell=2$ with $r=2,4$. The ordinary path bound in \eqref{eq:path}
improves on \eqref{eq:order} precisely for
\[
 \ell\ge
 \begin{cases}
 3 & r=2,\\
 5 & r=3,4,\\
 4 & r=5,\\
 3 & r=6,7,\\
 2 & r\ge8.
 \end{cases}
\]
The two ordinary formulas agree at $(r,\ell)=(2,2),(4,4)$.
\end{proposition}
\begin{proof}
The ratios of the earlier bounds to the path bounds are
$\ell D(r)/A(r)$ for the uniform border bound and half this for
ordinary rank, except that at $r=2$ both ratios are the former.
For $r\ge3$, $D(r+1)/D(r)=4-2/r$ exceeds
$A(r+1)/A(r)=3+1/A(r)$, since $A(r)>r$.
Thus $D(r)/A(r)$ increases from $r=3$ onward. Substitution at
$r=2,\ldots,8$ gives the stated thresholds.
\end{proof}

These comparisons use the same formal caps. After reducing $\ell$ to
$\min\{\ell,r\}$, the ordinary path bound gives no strict improvement
for $r=2,3,4$, since each threshold exceeds $r$.
Also compare with direct expansion on all but one site. Writing $m=d-t+1$, the ordinary path count beats $\ell^{d-1}$
exactly when $mA(r)<\ell^m$, by cancellation. At $d\le2r-2$ this
requires $A(r)<\ell$, impossible after that reduction. Similarly
$P_\ell(r)<\ell^{d-1}$ exactly when
$A(r)<\ell^{\max\{d+3-2r,0\}}$.

\section{Lower bounds at fixed cut rank and fixed local dimension}\label{sec:lower}

We first fix the cut bound and let the order grow. We then vary
the cut bound, first in the full tensor space and then on a set of
binary words that gives the quadratic lower bound.

\subsection{The \texorpdfstring{$W$}{W} state}\label{sec:W}

Let $e_0,e_1$ be the two coordinate vectors. Let $W_d$ be the sum
of the $d$ products with one $e_1$ and all other factors $e_0$.
For background see \cite[Sec.~VIII]{mps} and the proof of
\cite[Proposition~13]{cjz}.

\begin{proposition}\label{prop:W}
For $d\ge2$ every flattening of $W_d$ has rank at most two, and
$\br(W_d)=2$ while $R_{\CC}(W_d)=d$.
\end{proposition}
\begin{proof}
For the border rank upper bound take the limit as $\tau\to0$ of
\[
 \frac{(e_0+\tau e_1)^{\otimes d}-e_0^{\otimes d}}{\tau}.
\]
At a multi-index with $j\ge1$ ones the entry is $\tau^{j-1}$. The
all-zero entry is zero. This proves the border rank upper bound,
and hence the cut bounds by Section~\ref{sec:related}.

The following substitution argument for the lower bound works over any
field. Compare \cite[Lemma~4.2]{spectrum}. Allow an additional term
$c e_0^{\otimes d}$. We show by induction that the sum still requires
at least $d$ products. For $d=1$ the $e_1$ coordinate is one. For
$d\ge2$ some term in any decomposition has first factor
$u_0e_0+u_1e_1$ with $u_1\ne0$, by the entry with only the first
index one. Contract with $(1,-u_0/u_1)$. This kills that term and
leaves $W_{d-1}+(c-u_0/u_1)e_0^{\otimes(d-1)}$. The induction
hypothesis applies. Taking $c=0$ and using the defining sum proves
the ordinary rank assertion. Finally, border rank at most one would
force every flattening rank to be at most one, hence ordinary rank
at most one by Section~\ref{sec:pivot}. This contradicts $d\ge2$.
\end{proof}

\subsection{Counting free coordinates}

Fix $d\ge1$ and $n_i\ge1$. Write $b=\sum_i(n_i-1)$ and
$\Omega=\prod_{i=1}^d\{0,\ldots,n_i-1\}$. A tensor supported on
$U\subseteq\Omega$ has zero entries outside $U$. The usual parameter
count still works if we test just the entries on $U$.

\begin{lemma}[Selected coordinates]\label{lem:support}
Suppose an integer $k\ge0$ satisfies $k(b+1)<|U|$. There is a nonzero polynomial
in the entries on $U$ vanishing on every complex tensor of border
rank at most $k$. For equal local dimensions there is also an integer tensor $X$, positive on $U$ and
zero elsewhere, with $\br(X_{\CC})>k$. For every cut, $X_{\CC}$ has
the maximum rank on that cut among complex tensors supported on $U$.
\end{lemma}
\begin{proof}
Consider the map sending $k$ scalars $c_j$ and $kd$ vectors
$v_{ij}\in\CC^{n_i}$ with $v_{ij}(0)=1$ to
\[
 \left(\sum_{j=1}^k c_j\prod_{i=1}^d v_{ij}(a_i)\right)_{a\in U}.
\]
The polynomial ring in the $k(b+1)$ parameters has
transcendence degree smaller than $|U|$. Thus the displayed
coordinates satisfy a nonzero polynomial relation $f$.

Substitute a sum of $k$ unrestricted products into $f$. When every
factor entry is nonzero, divide each factor by its leading entry
and take $c_j$ to be the product of the leading entries in term $j$. Hence the
substitution vanishes on a product of infinite sets
$\CC\setminus\{0\}$ and so vanishes identically. Padding by zero
terms covers shorter sums, and continuity extends the equation
to border rank at most $k$.

For the second statement take $n_i=n$. For each cut $S$, maximize the flattening rank over all complex
arrays supported on $U$. A minor of this size that is nonzero at a
maximizer gives a nonzero polynomial $g_S$ in the free entries, with
zeros substituted elsewhere. Multiply $f$ by all $g_S$ and by all
the coordinate variables on $U$. The product is nonzero, so it
cannot vanish everywhere on $\{0,1,2,\ldots\}^{U}$. Choose an
assignment where it does not vanish. It is positive on $U$, all
chosen minors survive, and $f$ rules out the rank budget even for
approximants with entries outside $U$.
\end{proof}

\begin{proposition}[All coordinates free]\label{prop:dimension}
For every $d,n\ge1$ there is a tensor $X$ of local dimensions $n$
with nonnegative integer entries, cut ranks at most
$n^{\lfloor d/2\rfloor}$ and
\[
 \br(X_{\CC})\ge \left\lceil\frac{n^d}{d(n-1)+1}\right\rceil .
\]
\end{proposition}
\begin{proof}
One side of each cut has at most $\lfloor d/2\rfloor$ sites.
Apply Lemma~\ref{lem:support} to $U=\Omega$ with $k$ one less
than the stated lower bound.
\end{proof}

For $d=2m+1$ and $r=n^m$, the resulting lower bound is
\begin{equation}\label{eq:odd}
 \left\lceil\frac{n r^2}{(2m+1)(n-1)+1}\right\rceil .
\end{equation}
For example, consider five qubits. Every cut has at most two
qubits on one side, so $r=4$ works for the whole space.
A sum of five normalized products with their scalars gives only
$5\cdot 6=30$ parameters for $32$ entries. Thus some five-qubit
tensors have complex border rank at least six.
For the dimensions of secant varieties of products of projective
lines see Catalisano, Geramita and Gimigliano \cite[Theorem~4.1]{cgg}.
Here we use only the elementary lower bound.

At order three, taking $n=r$ shows that a universal bound without
a separate local constraint must be at least $r^3/(3r-2)$.
See Friedland \cite[Corollary~3.7]{fried} for the classical generic
rank count. For $r\ge3$ we may take $k=r$ in Lemma~\ref{lem:support}.
For $r=2,3,4,5$ the count gives lower bounds $2,4,7,10$, respectively.
The following classical calculation improves the lower bound for $r=3$.
\begin{proposition}\label{prop:koszul}
The real alternating tensor $\epsilon$ on three coordinates with
$\epsilon_{012}=1$ has all cut ranks at most three and
$\br(\epsilon_{\CC})\ge5$.
\end{proposition}
\begin{proof}
Use the Koszul flattening of the determinant tensor as in
\cite[Lemmas~1.5 and 1.11]{dm}. For a complex $3\times3\times3$
array $Y$ form the nine by nine matrix
\[
 L(Y)_{(i,a),(j,b)}=\sum_t \epsilon_{ijt}Y_{tab}.
\]
For $Y=x\otimes y\otimes z$ the blocks are
$(\sum_t\epsilon_{ijt}x_t)yz^\mathsf T$. Thus $L(Y)$ factors through
the three by three skew matrix with entries $\sum_t\epsilon_{ijt}x_t$,
whose determinant vanishes. Each product contributes rank at most
two, so $\det L(Y)=0$ at rank at most four and by continuity at
border rank at most four. For $Y=\epsilon_{\CC}$, direct substitution
gives $L(Y)F=(\operatorname{tr} F)I_3-F^\mathsf T$ on three by three
matrices. If this vanishes, taking the trace gives
$2\operatorname{tr}F=0$, hence $F=0$. Thus $L(Y)$ is invertible.
The cut bound follows from the format.
\end{proof}

\subsection{A quadratic obstruction on binary sites}\label{sec:qubits}

In \eqref{eq:odd} the denominator grows with the order for fixed
$n\ge2$. To obtain a quadratic lower bound at $n=2$, we change
both the order and the set of free coordinates. In
Figure~\ref{fig:cover}, compare the zero block forced by the weight
condition with the three groups of positions used to attain the rank.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[chart,x=1cm,y=1cm]
  \fill[mist] (0,0) rectangle (5.05,-.92);
  \fill[faint] (0,-.92) rectangle (2.1,-2.55);
  \draw (0,0) rectangle (5.05,-2.55);
  \draw (0,-.92)--(5.05,-.92) (2.1,0)--(2.1,-2.55);
  \node at (1.05,.37) {$|v|\le1$};
  \node at (3.575,.37) {$|v|\ge2$};
  \node[anchor=east] at (-.1,-.46) {$|u|\le1$};
  \node[anchor=east] at (-.1,-1.735) {$|u|\ge2$};
  \node at (1.05,-.46) {$A$};
  \node at (3.575,-.46) {$B$};
  \node at (1.05,-1.735) {$C$};
  \node at (3.575,-1.735) {$0$};
  \draw (5.22,0)--(5.37,0)--(5.37,-.92)--(5.22,-.92);
  \node[anchor=west] at (5.39,-.46) {$s+1$};
  \draw (0,-2.7)--(0,-2.85)--(2.1,-2.85)--(2.1,-2.7);
  \node at (1.05,-3.17) {$s'+1$};
  \node at (7.82,.37) {$|u|$};
  \node at (10.03,.37) {$|v|$};
  \node[mute] at (12.03,.37) {pairs};
  \foreach \y/\lab/\target/\group in {-.46/{0,1}/2/B,-1.58/2/1/C,-2.7/3/0/C}{
    \node[plate,minimum width=10mm] (l) at (7.82,\y) {$\lab$};
    \node[plate,minimum width=10mm] (r) at (10.03,\y) {$\target$};
    \draw[flowarrow] (l.east)--node[above,inner sep=1pt]{$\group$}(r.west);
  }
  \node at (12.03,-.46) {$s+1$};
  \node at (12.03,-1.58) {$\min\{\binom{s}{2},s'\}$};
  \node at (12.03,-2.7) {$1$};
\end{tikzpicture}
\caption{A cut with $s=|S|$ and $s'=|S^c|$ on words of weight at most
three. Left, the $s+1$ top rows and $s'+1$ left columns cover all
possible nonzeros. Blocks can be empty. The row and column words
$u,v$ force a zero wherever $|u|+|v|>3$, including in $B,C$.
Right, for $4\le s\le s'$, arrows pair distinct rows and columns
by weight in the indicated blocks to obtain \eqref{eq:profile}.}
\label{fig:cover}
\end{figure}

\smallhead{The support and its size}
Let $d=r-2$ and take $U$ to be the binary words of length $d$
with at most three ones. For any $X$ supported on $U$, choose a
cut $S\mid S^c$. At a nonzero entry either the row word or
the column word has weight at most one. There are $|S|+1$ such
rows and $|S^c|+1$ such columns. This covers all nonzero entries, so the rank is at most $d+2$. In the notation
of Figure~\ref{fig:cover} we have
\[
 \begin{pmatrix} A&B\\ C&0\end{pmatrix}
  =\begin{pmatrix} I_{|S|+1}&0\\ 0&C\end{pmatrix}
   \begin{pmatrix} A&B\\ I_{|S^c|+1}&0\end{pmatrix}.
\]

Choosing the positions of the ones gives
\begin{equation}\label{eq:cubic}
 |U|=\sum_{j=0}^3\binom dj
     =\frac{(d+1)(d^2-d+6)}6.
\end{equation}
A normalized product has $d+1$ parameters including its scalar.
Thus Lemma~\ref{lem:support} gives a tensor of complex border rank
at least $\lceil(d^2-d+6)/6\rceil=Q(r)$ with positive integer entries
on $U$ and zero elsewhere. It simultaneously maximizes the rank of
each cut among tensors supported on $U$. Every singleton rank is at
most two. It remains to compute the maxima.

\begin{proposition}[Ranks on words of weight at most three]\label{prop:profile}
Let $s\le s'$ be the two side sizes of a cut, with $s+s'=d$. The largest
rank on this cut among complex tensors supported on $U$ is
\begin{equation}\label{eq:profile}
 \rho(s,s')=
 \begin{cases}
   2^s & s\le3,\\
   s+2+\min\{\binom s2,s'\} & s\ge4.
 \end{cases}
\end{equation}
\end{proposition}
\begin{proof}
Use the smaller side for rows. For a lower bound it suffices to
match distinct rows to distinct columns at positions in $U$.
Placing ones there and zeros elsewhere yields an identity minor
after ordering the matched indices. This is the usual term rank
argument for a matrix pattern \cite[Chap.~2]{murota}.

For $s\le3$, match each row word to its bitwise complement in the
first $s$ positions of the column word, filling the rest with zeros.
The total weight is $s$. This uses every row.

For $s\ge4$, one cover has $s+s'+2$ lines as in Figure~\ref{fig:cover}.
Another uses all rows of weight at most two and the all-zero column.
These $s+2+\binom s2$ lines suffice since a row of weight at least
three can meet $U$ only in that column. The smaller count gives
the asserted upper bound.

To attain this bound, follow the arrows in Figure~\ref{fig:cover}.
First match
all $s+1$ rows of weight at most one to distinct columns of weight
two. There is room since $\binom{s'}{2}\ge\binom s2\ge s+2$ for $s\ge4$.
Next pair $\min\{\binom s2,s'\}$ rows of weight two with distinct
columns of weight one. Finally match one row of weight three to
the all-zero column. Each matched position has total weight at most
three, and neither rows nor columns repeat.
\end{proof}

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:qubits}]
The cover and the smaller side of a cut give the two upper bounds
$d+2$ and $2^{\lfloor d/2\rfloor}$. Take a balanced cut,
$s=\lfloor d/2\rfloor$. For $d\le7$, \eqref{eq:profile} gives $2^s$,
which equals $d+2$ only at $d=6$. In particular seven qubits give
maximum rank eight. For $d\ge8$, we have $s\ge4$ and
$s'\le s+1\le\binom s2$, so the same formula gives $d+2$.
\end{proof}

\subsection{How much does the choice of support gain?}

A diagonal example first gives a useful benchmark, especially at $r=3$.
\begin{proposition}[A diagonal across one cut]\label{prop:diag}
For $r\le 2^u$ and $u\ge1$ there is a real tensor on $2u$ qubits with
every cut rank at most $r$ and complex border rank exactly $r$.
\end{proposition}
\begin{proof}
Pick $r$ distinct row words and $r$ distinct column words of length $u$.
Put ones in the $r$ matched positions and zeros elsewhere. Each position
gives a coordinate product, so $r$ terms suffice over either field.
The cut between the two groups exhibits an identity minor of size $r$.
Its rank forces the same lower bound even for limits.
\end{proof}

For each $r\ge3$, take the integer $m$ with $2^m\le r<2^{m+1}$.
Proposition~\ref{prop:dimension} at order $2m+1$ gives the lower bound
\[
 F(m)=\left\lceil\frac{4^m}{m+1}\right\rceil .
\]
This gives the largest full-array count for binary sites under the
ambient cut bound $2^{\lfloor d/2\rfloor}\le r$. Indeed $d\le2m+1$, and
$k(d+1)<2^d$ implies $k(d+2)<2^{d+1}$.
Table~\ref{tab:qubits} compares the lower bounds from these three
constructions. Since we seek a bound uniform in the order, the examples
may use different numbers of sites. At $r=10$ the full array on seven
sites gives $16$, while the weight restriction on eight sites gives $11$.
Three further values show how the comparison changes.
\[
\begin{aligned}
 r=12 &\qquad Q(12)=16=F(3),\\
 r=13 &\qquad Q(13)=20>16=F(3),\\
 r=16 &\qquad Q(16)=32<52=F(4).
\end{aligned}
\]
The first strict gain comes at $r=13$, with eleven sites for $Q$
against seven for $F$. At the next power of two, $F$ leads again.

\begin{table}[!ht]
\centering
\caption{Uniform complex border rank on qubits. Each of the first
three rows gives a lower bound. The full array uses $2m+1$ sites and
the weight restriction uses $r-2$. The last two rows compare general
upper bounds. For a sharper result at $r=3$, see \protect\hyperlink{questions}{\emph{Questions}} and
Qi~\cite{qi}.}
\label{tab:qubits}
\smallskip
\begin{tabular*}{.96\linewidth}{@{\extracolsep{\fill}}lrrrrr@{}}
\toprule
Cut bound $r$ & 3&4&5&8&10\\
\midrule
Diagonal (Proposition~\ref{prop:diag}) & 3&4&5&8&10\\
All coordinates $F(m)$ & 2&6&6&16&16\\
Weight at most three $Q(r)$ &1&2&2&6&11\\
\midrule
Interpolation $K_2^*(r)$ &48&640&8\,960&28\,114\,944&6\,372\,720\,640\\
Paths $P_2(r)$ &52&640&7\,744&13\,434\,880&1\,934\,884\,864\\
\bottomrule
\end{tabular*}
\end{table}

\begin{proposition}[Comparison including rounding]\label{prop:comparison}
Let $r\ge3$ and $2^m\le r<2^{m+1}$. Then $Q(r)<r$ for $r\le9$
and $Q(r)>r$ for $r\ge10$.
The diagonal bound $r$ exceeds $F(m)$ only at $r=3,7$ and ties
it only at $r=6$. We have $Q(r)>F(m)$ exactly for
\[
 13\le r\le15,\qquad 21\le r\le31,\qquad r\ge35,
\]
and $Q(r)=F(m)$ exactly at $r=12,20$. Comparing $Q(r)$ with
$\max\{F(m),r\}$ gives the same intervals of strict gain and the
same two ties.
At powers of two the gain over $F(m)$ is logarithmic. For $r=2^m$
and $m\ge6$,
\[
 6Q(r)<(m+1) F(m)<7Q(r).
\]
\end{proposition}
\begin{proof}
Check $Q(r)<r$ directly for $3\le r\le9$. For $r\ge10$,
$r^2-11r+12=(r-10)(r-1)+2>0$, so $Q(r)>r$. For $m\ge3$,
$2^m\ge2(m+1)$ by induction, so $F(m)\ge2^{m+1}>r$.
Check $m=1,2$ separately.

For $r=2^m$ we have
\[
 r^2\le(m+1)F(m)\le r^2+m,\qquad
 r^2-5r+12\le6Q(r)\le r^2-5r+17.
\]
If $m\ge6$, then $r\ge64$ and $m<r$, so $r^2-5r+17<r^2$ and
$6(r^2+m)<7(r^2-5r+12)$. This proves both inequalities.
In particular $Q(2^m)>F(m)$ for $m\ge6$, and $Q(r)$ is nondecreasing
for $r\ge3$, while $F(m)$ stays fixed until the next power of two.

For $m=1,\ldots,5$ we have $F(m)=2,6,16,52,171$, respectively.
On each interval $Q(r)>F(m)$ exactly when $r^2-5r+12>6F(m)$.
One has equality of the counts when
$6(F(m)-1)<r^2-5r+12\le6F(m)$.
Substituting the five values gives the listed ranges. In particular $F(5)=171>146=Q(32)$, whereas
$F(6)=586<632=Q(64)$.
\end{proof}

\section{A limit on counting free coordinates}\label{sec:counting}

Theorem~\ref{thm:counting} follows from the known dimension
formula for tensor train varieties \cite{bfhp}. We give a direct polynomial proof to see how the
prefix ranks limit the test in Lemma~\ref{lem:support}. Write $q_i$
for a bound on the rank after the first $i$ sites. We allow ranks to fall below their bounds.

\begin{proposition}[Varying prefix bounds]\label{prop:prefix}
Let $n_i\ge1$. Take positive integers $q_0,\ldots,q_d$ with
$q_0=q_d=1$ and $q_i\le n_i q_{i-1}$ for $1\le i\le d$. Put
\begin{equation}\label{eq:prefix}
 N(q)=1+\sum_{i=1}^d(n_i q_{i-1}-q_i)q_i .
\end{equation}
For complex tensors satisfying these prefix bounds, any set of more than
$N(q)$ entries satisfies a common nonzero polynomial relation. Thus
$|U|\le N(q)$ if every nonnegative integer assignment on $U$ extends
to such a tensor.
\end{proposition}

When $q$ can occur as the exact rank profile, $N(q)$ matches the projective
dimension plus one in Borovik et al.\
\cite[Lemma~5.2, Corollaries~5.3 and~6.5, Remark~6.4]{bfhp}.
See also Haegeman et al.\ \cite[Theorem~14]{hm} for full-rank
matrix product states and Savostyanov \cite[Secs.~4--5]{sav}
for nested index sets in tensor train interpolation.

\begin{proof}
A row with a fixed prefix of length $i$ is an array on the last
$d-i$ sites. Start with the whole tensor as a single row. At site
$i$, extend each of the $q_{i-1}$ listed prefixes in all $n_i$ ways.
The resulting rows belong to the next prefix flattening, so their
span has dimension at most $q_i$. Select $q_i$ positions whose rows
span it, padding a basis with extra positions if necessary. Figure~\ref{fig:prefix}
shows why only the unselected rows need new coefficients at this step.
\begin{figure}[!ht]
\centering
\begin{tikzpicture}[chart]
  \node[block,minimum width=29mm] (prev) at (0,0)
    {$q_{i-1}$ listed rows\\prefix length $i-1$};
  \node[plate,minimum width=30mm] (all) at (4.25,0)
    {$n_i q_{i-1}$ extensions\\prefix length $i$};
  \node[block,minimum width=47mm] (keep) at (9.7,.75)
    {$q_i$ selected rows\\carry into the next list};
  \node[probe,minimum width=47mm] (other) at (9.7,-.75)
    {$n_i q_{i-1}-q_i$ other rows\\$q_i$ coefficients each};
  \draw[flowarrow] (prev)--node[above]{$n_i$}(all);
  \draw[flowarrow] (all.east)--(keep.west);
  \draw[flowarrow] (all.east)--(other.west);
\end{tikzpicture}
\caption{Arrows follow the selection of rows. Distinct positions can
have identical rows. To reconstruct, start with the one scalar at
$i=d$ and work backwards, using the coefficients in the dashed box.}
\label{fig:prefix}
\end{figure}

The last list contains one scalar. To recover the previous list,
express the $n_iq_{i-1}-q_i$ other rows as linear combinations of the
$q_i$ selected rows, then regroup the extensions. Reversing all steps
for fixed choices gives polynomials in $N(q)$ variables. If $|U|>N(q)$,
the transcendence degree argument of Lemma~\ref{lem:support} gives
a nonzero relation for each choice. The selected rows may depend on
the tensor. Multiplying the relations for all finitely many choices
gives one nonzero polynomial vanishing on every admissible tensor.
It cannot vanish on the whole grid
$\{0,1,2,\ldots\}^U$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:counting}]
Take $q_i=\min\{r,\prod_{j\le i} n_j,\prod_{j>i} n_j\}$.
The extra bounds are automatic from the matrix sizes. Moving site $i$
multiplies the row count by $n_i$ and divides the column count by
$n_i$, so $q_i\le n_iq_{i-1}$ and $q_{i-1}\le n_iq_i$.
Since $q_{i-1}q_i\le r^2$ and $2q_{i-1}q_i\le q_{i-1}^2+q_i^2$,
\[
  2(n_i q_{i-1}-q_i)q_i+q_i^2
     \le 2(n_i-1)r^2+q_{i-1}^2 .
\]
The squares telescope as $q_0=q_d=1$. Hence
$N(q)\le1+br^2\le(b+1)r^2$, and Proposition~\ref{prop:prefix} gives the claim.
\end{proof}

For eight qubits at $r=10$, the bounds are $q=(1,2,4,8,10,8,4,2,1)$.
Equation~\eqref{eq:prefix} gives $N(q)=220$.
Thus $9k<|U|$ for free entries forces $k+1\le25$. The weight restriction
in Table~\ref{tab:qubits} gives a lower bound of $11$.

\section{When each cut admits an approximation}\label{sec:metric}

For any sequence of positive tolerances, He \cite[Theorem~2]{he}
constructs unit qubit states of unbounded complex border rank with rank-one
approximations within tolerance on every cut. Li \cite[Theorems~1.1--1.2 and p.~4]{li}
bounds product counts using the mean cut entropy and prescribed accuracy.

For complex inputs of norm at most one, Cala \cite[Theorem~2]{cala}
bounds the distance to the set satisfying all cut constraints by a function
of the root mean square Schmidt tail over uniform random cuts. This
function tends to zero at zero uniformly in order and dimensions.
We use the order-dependent power estimate in \cite{sim} for the worst cut over either field.

\begin{corollary}\label{cor:metric}
For each integer $r\ge1$ there exist an integer $N\ge1$ and a constant
$C>0$, depending only on $r$, that work over both fields.
Let $d\ge2$, $n_i\ge1$, $\norm{X}_F^2=1$ and $\eta\ge0$.
If for each cut $S$ there is a tensor $Z_S$ over $\FF$ with
$\rank (Z_S)_{[S]}\le r$ and $\norm{X-Z_S}_F^2\le\eta$, then a
single tensor $Y$ over $\FF$ satisfies
\[
 \rank Y_{[S]}\le r \quad(S\subseteq I),\qquad
 \bigl(\norm{X-Y}_F^2\bigr)^N\le C d^N\eta .
\]
At every site the local support of $Y$ is contained in that of $X$.
The bounds of Proposition~\ref{prop:old} and, when $r,\ell\ge2$,
Theorem~\ref{thm:main} hold for this same $Y$. One can take $\ell=r$ or
any positive integer bounding the singleton ranks of $X$ or those
of $Y$. In particular $n_i\le\ell$ for all $i$ suffices.
\end{corollary}
\begin{proof}
Take $N,C$ and a common approximant $Z$ from
\cite[Theorem~1.1, equation~(2)]{sim}. Let $\Pi$ be the product of
orthogonal projections onto the local supports of $X$.
Each fixes $X$ and cannot increase Frobenius distances, since it acts
on the columns of a singleton flattening. Thus $Y=\Pi Z$ satisfies
$\norm{X-Y}_F^2\le\norm{X-Z}_F^2$. At each site the other projections act by
right multiplication, so all columns stay in the projected space.
In particular $\rank Y_{[\{i\}]}\le\rank X_{[\{i\}]}\le n_i$.
Local maps cannot increase cut ranks (Section~\ref{sec:pivot}).
The two results now apply with the stated caps.
\end{proof}

\section*{\texorpdfstring{\hypertarget{questions}{Questions}}{Questions}}

For qubits, can a polynomial in $r$ replace $P_2(r)$?
Theorem~\ref{thm:qubits} forces at least quadratic growth.
Theorem~\ref{thm:counting} rules out any higher growth from the
test $k(b+1)<|U|$ for free coordinates $U$.

For qubits at $r=3$, the numbers $48$ and $52$ in Table~\ref{tab:qubits}
only compare two general formulas. For the sharp three-term limit over
$\CC$, see Qi's third secant criterion \cite[Theorem~1.4 and
Secs.~2.3--2.4]{qi}. Can one construct such a limiting family directly
from the pivot?

\begingroup
\small
\smallhead{Formalization}
The Lean~4 proofs of Theorem~\ref{thm:main} end in
\texttt{PathRanks.lean}, with comparisons in \texttt{PathCompare.lean}.
See \texttt{Refinement.lean} and \texttt{HalfRank.lean} for
Proposition~\ref{prop:old}, \texttt{LocalLower.lean} and
\texttt{CutAttainment.lean} for Theorem~\ref{thm:qubits},
\texttt{CutComparison.lean} for Proposition~\ref{prop:comparison},
\texttt{CutCounting.lean} for Theorem~\ref{thm:counting},
\texttt{Unequal.lean} for Lemma~\ref{lem:support} and
\texttt{PathApproximation.lean} for Corollary~\ref{cor:metric}.

\href{https://github.com/ixixi/flattening-border-rank/tree/v1.2.1}{Tag \texttt{v1.2.1}}
of \url{https://github.com/ixixi/flattening-border-rank} includes
the \TeX{} sources, PDFs and \texttt{FORMALIZATION.md}. Lean code is fixed at
\href{https://github.com/ixixi/flattening-border-rank/tree/827d6e6cb16712d6fda4d5f9957e68de27e23f2f/FlatteningBorderRank}{commit \texttt{827d6e6cb167}}.
\texttt{checks/Verify.lean}
prints types, proof terms and axioms. For \cite{sim} we use code v1.1.0
and exposition v1.1.1.

\smallhead{AI assistance}
AI systems contributed to proofs, literature searches, formalization,
writing, diagrams and typesetting. AI feedback and a supplementary
AI-generated note suggested expanding noncommuting directions and
interpolating homogeneous parts. The feedback also proposed the local
projections and the five-qubit example. AI systems developed and
formalized the weight-three argument. Later AI reviews suggested
comparing supports, counting matrix product parameters and refining
the count at the last site. They also proposed the split in
Lemma~\ref{lem:split} and the combination of bounds that halves the
ordinary count in Proposition~\ref{prop:half}. An AI-generated note
supplied the path expansion and proposed its rank bounds. The proof
here uses two finite differences and, for a nonreal root, constructs
a complex structure on the real space.
\par\endgroup

\appendix
\section{Reducing the dimension of a common matrix space}\label{sec:commute}

We return to \eqref{eq:readout} with $S=P\cup Q$, $p=|S|$,
$M=d-p$ and $q\ge2$. The following argument proves
Proposition~\ref{prop:old} independently of the path expansion.

Now use the cut $S\mid G$. The rows of $X_{[S]}$ are indexed by
$(a_P,a_Q)$ and its columns by $a_G$. Multiplying on the right by
$\bigotimes_{i\in G}z_i$ gives a vector in its column space. Reshaping
that vector gives $T(z)$. The column space has dimension
$\rank X_{[S]}\le q$. Reshaping, restricting to the pivot indices
and multiplying by $C^{-1}$ are fixed linear operations. Hence
\begin{equation}\label{eq:span}
 W=\Span_{\FF}\{F(z):z\text{ a family of probes on }G\},
 \qquad \dim W\le q.
\end{equation}
In particular $W$ contains $I_q$ and all $M_{i,b}$.

We now use only this description of the tensor, writing $\omega$
for a full index and $x=\omega_S$ for its restriction to $S$.
By \eqref{eq:readout} there are linear functionals $L_x$ on
$\Mat_q(\FF)$ such that
\begin{equation}\label{eq:representation}
 X(\omega)=L_x\left(\prod_{i\in G}M_{i,\omega_i}\right).
\end{equation}
In what follows allow any such functionals and any choices of matrices
commuting across distinct sites. We require only that the choices
and the identity lie in a common subspace $W$ of $\Mat_q(\FF)$.
We do not assume that $W$ is closed under multiplication.

\begin{lemma}[Two ways to split a product]\label{lem:split}
Suppose $q\ge2$, $\dim W\le k$ and two choices $A,B$ at site $i\in G$
fail to commute. Then $k\ge3$. We can write $X$ as a sum of two tensors
of the form \eqref{eq:representation} with dimension bounds
$k-1,k-2$, or as a sum of three with bound $k-2$ for each.
All summands keep the same $S,G,q$.
\end{lemma}
\begin{proof}
Write $[A,B]=AB-BA$. At an entry $(u,v)$ where $[A,B]$ is nonzero set
\[
 f(T)=\frac{[T,B]_{uv}}{[A,B]_{uv}},\qquad
 g(T)=\frac{[A,T]_{uv}}{[A,B]_{uv}}.
\]
These linear forms send $A,B$ to $(1,0),(0,1)$ and annihilate $I_q$
and every choice at the other sites. Thus $W_1=W\cap\ker f$ loses
one dimension and $W_2=W_1\cap\ker g$ loses another, since $B\in W_1$.
As $I_q\in W_2$ we have $k\ge3$.

Move site $i$ to the front and call the remaining product $U$.
For each choice $T$ at site $i$, write
\[
 L_x(TU)=L_x((T-f(T)A)U)+L_x(A f(T)I_q U).
\]
Figure~\ref{fig:roles} shows both substitutions. At site $i$ the first
summand uses choices in $W_1$. The second uses choices in $W_2$
because $A$ acts inside the new functional.
To get three terms, replace $T-f(T)A$ in the first summand by
$T-f(T)A-g(T)B$ and add $L_x(Bg(T)I_qU)$. All three now use
$W_2$. Each replacement commutes with every choice on the other
sites, since $T,A,B$ do.
\end{proof}

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[chart]
  \node[block,minimum width=43mm,minimum height=11mm] (root) at (0,0)
   {$L_x(TU)$\\$T\in W,\ \dim W\le k$};
  \node[plate,minimum width=60mm,minimum height=17mm] (left) at (-3.45,-1.93)
   {$T\longmapsto T-f(T)A$\\$L_x$ unchanged\\
    $W_1=W\cap\ker f,\quad\dim W_1\le k-1$};
  \node[plate,minimum width=60mm,minimum height=17mm] (right) at (3.45,-1.93)
   {$T\longmapsto f(T)I_q$\\$L_x\longmapsto L_x(A\,\cdot\,)$\\
    $W_2=W_1\cap\ker g,\quad\dim W_2\le k-2$};
  \draw[flowarrow] (root.south west)--(left.north);
  \draw[flowarrow] (root.south east)--(right.north);
  \node at (0,-1.93) {\Large $+$};
\end{tikzpicture}
\caption{Two summands when $[A,B]\ne0$. Each arrow substitutes for
every choice $T$ at site $i$. The factors of $U$ are unchanged and lie
in both kernels. On the right, moving $A$ into the functional leaves only
multiples of the identity at site $i$, so the second kernel is available.}
\label{fig:roles}
\end{figure}

\smallhead{The cost of a split}
For $a\ge0$ and $s\ge1$ define $C_a(s)=\binom{a+s-1}{s-1}$.
In particular $C_0(q)=1$ and $C_{q-1}(q)=D(q)$.
The number of variables available for interpolation will be at most
one less than the dimension bound for $W$.

\begin{proposition}\label{prop:induction}
In \eqref{eq:representation} suppose $q\ge2$, $1\le p\le2(q-1)$
and $n_i\le\min\{q,\ell\}$. For every integer $k$ with
$1\le k\le q$ and $\dim W\le k$ we have
\begin{equation}\label{eq:induction}
 \begin{aligned}
 \br(X)&\le \ell^{p-1} C_{k-1}(q) &&(\FF=\CC),\\
 R_{\FF}(X)&\le(M+1)\ell^{p-1} C_{k-1}(q) &&(\FF=\RR,\CC).
 \end{aligned}
\end{equation}
\end{proposition}
\begin{proof}[Reduction to commuting choices]
Induct on $k$. For $k=1$ every choice is scalar times $I_q$.
This gives one product on $G$ with coefficient $L_x(I_q)$ on $S$.
Fixing all but one index of $S$ uses at most $\ell^{p-1}$ products.

In the noncommuting case use the two summands of Lemma~\ref{lem:split}.
For \eqref{eq:induction} the dimension bound $k-1$ suffices for both.
Section~\ref{sec:half} uses the sharper bound $k-2$ for the second.
We have
\[
 (k-1)C_{k-1}(q)=(q+k-2)C_{k-2}(q)
 \ \ge\ 2(k-1)C_{k-2}(q),
\]
since $k\le q$. Thus adding the two inductive bounds fits within
\eqref{eq:induction}. For ordinary rank concatenate the decompositions.
For border rank take each squared error below $\eta/4$ and use
$\norm{U+V}_F^2\le2\norm U_F^2+2\norm V_F^2$ on the two errors
to obtain squared error below $\eta$ for any $\eta>0$.

Sections~\ref{sec:coeff} and~\ref{sec:count} prove \eqref{eq:induction}
when all choices commute, completing the induction.
\end{proof}

\section{The coefficients that determine the tensor}\label{sec:coeff}

Suppose all choices commute and $2\le k\le q$. Put $a=k-1$.
For each $M_{i,b}$ subtract its first diagonal entry $c_{i,b,0}$
times $I_q$. The resulting matrices still commute. Their span in
$W$ misses $I_q$, since its elements have first diagonal entry zero.
Choose a basis of this span and append zeros until the list has
length $a$. Denote these commuting matrices by $B_1,\ldots,B_a$. Then
\[
 M_{i,b}=c_{i,b,0}I_q+\sum_{j=1}^a c_{i,b,j}B_j .
\]
At fixed matrix size $q$, each split in Lemma~\ref{lem:split}
reduces the number of interpolation variables by at least one.

For coefficient matrices in read-once oblivious algebraic branching
programs see \cite[Definition~2.5 and Theorem~2.6]{bt}. Ramya and
Tengse \cite[Theorem~1.10 and Remark~1.14]{rt} simulate a given
commutative program over $\CC$ by a diagonal one at cost linear
in the number of variables for fixed width. For products in a
commutative algebra see \cite[Lemma~10]{bms}.

Over $\RR$ extend the matrices and functionals by complex linearity.
Fix $x=\omega_S$ and write $X_x$ for the slice on $G$.
Tensor products retain the original positions of the factors.

\subsection{A local bound on the degree}\label{sec:spectral}

Each $B_j$ preserves the generalized eigenspaces of the others.
Refining the decomposition one matrix at a time gives a direct sum
of nonzero joint generalized eigenspaces $W_h$, $h\in\mathcal H$.
Write $\Pi_h$ for
their projections, $s_h=\dim W_h$, and $\lambda_{hj}$ for the
eigenvalue of $B_j$ on $W_h$. Then, writing $N_{hj}$ for the shifted operators,
\[
 \sum_h s_h=q,\qquad \sum_h\Pi_h=I_q,\qquad
 N_{hj}=B_j-\lambda_{hj}I_q .
\]
For $\alpha\in\N^{a}$ put $N_h^\alpha=\prod_j N_{hj}^{\alpha_j}$
and $|\alpha|=\sum_j\alpha_j$.

\begin{lemma}[Mixed products]\label{lem:mixed}
If $|\alpha|\ge s_h$, then $N_h^\alpha\Pi_h=0$.
\end{lemma}
\begin{proof}
Start with $W_h$ and take successive images under the factors in
$N_h^\alpha$. Commutativity keeps every image invariant under all
$N_{hj}$. On a nonzero such image no $N_{hj}$ is injective, since
each vector is killed by some power. Thus every step before zero
strictly decreases dimension.
\end{proof}

Let $z=(z_1,\ldots,z_a)$ be the interpolation variables. With $e_{i,b}$
the coordinate vectors, put
\begin{equation}\label{eq:poly}
 p_{i,h}(z)=\sum_b
   \left(c_{i,b,0}+\sum_{j=1}^{a} c_{i,b,j}(\lambda_{hj}+z_j)\right)e_{i,b},
 \qquad
 P_h(z)=\bigotimes_{i\in G}p_{i,h}(z).
\end{equation}
At coordinate $b$, substituting $z_j=N_{hj}$ in $p_{i,h}$ recovers
$M_{i,b}$. Thus each entry of $P_h$ gives the corresponding product
in \eqref{eq:representation}. Multiply on the right by $\Pi_h$ and sum
over $h$. Apply $L_x$ and Lemma~\ref{lem:mixed} to get, entrywise,
\begin{equation}\label{eq:jets}
 X_x=\sum_h\sum_{|\alpha|<s_h} w_{x,h,\alpha}[z^\alpha]P_h(z),
 \qquad w_{x,h,\alpha}=L_x(N_h^\alpha\Pi_h).
\end{equation}
The cutoff applies to the coefficients we use, even when $P_h$
has higher degree.

\subsection{Points for limits and directions for exact sums}\label{sec:grid}

For a component of size $s$ we must recover coefficients of degree
below $s$. For the border bound we use the evaluation method of
\cite[Sec.~2]{cala} and \cite[Lemma~4.1]{nie}. For the ordinary
bound we can first isolate each degree on a line. This saves one
variable in the evaluation problem. Write
\[
 H_a(s)=C_{a-1}(s)=\binom{a+s-2}{s-1}.
\]

\begin{lemma}[Two evaluation formulas]\label{lem:grid}
For $a,s\ge1$ there are points $\xi_u\in\RR^a$ and directions
$\theta_v\in\RR^a$ with $(\theta_v)_1=1$, indexed
by sets $U,V$ with $|U|\le C_a(s)$ and $|V|\le H_a(s)$.
There are complex weights such that for every $p\in\CC[z_1,\ldots,z_a]$
and every $|\alpha|<s$,
\begin{align}
 [z^\alpha]p
   &=\lim_{\substack{\tau\to0\\\tau\ne0}}
     \sum_{u\in U}\frac{A_{\alpha u}}{\tau^{|\alpha|}}p(\tau\xi_u),
         \label{eq:limit}\\
 [z^\alpha]p
   &=\sum_{v\in V} B_{\alpha v}[\tau^{|\alpha|}]p(\tau\theta_v).
         \label{eq:lines}
\end{align}
\end{lemma}
\begin{proof}
For $|\beta|<s$, pad $\beta$ with one more coordinate $s-1-|\beta|$.
This embeds the index set into the multisets of size $s-1$ on $a+1$
symbols, so it has at most $C_a(s)$ elements. The vectors
$(\xi^\beta)_{|\beta|<s}$ for real $\xi$ span the complex coordinate
space on this index set. Otherwise a nonzero polynomial would vanish
on the full real grid, contradicting polynomial identity over an
infinite subset in each variable. Choose a basis from these vectors
and express each coordinate vector in it. Thus
\begin{equation}\label{eq:delta}
 \sum_{u\in U} A_{\alpha u}\xi_u^\beta=\ind_{\alpha=\beta}
 \qquad (|\alpha|,|\beta|<s).
\end{equation}
This proves \eqref{eq:limit} on monomials of degree below $s$.
Each monomial of degree at least $s$ contributes a positive power
of $\tau$ and disappears in the limit.

For \eqref{eq:lines} take points $y_v$ and weights as in
\eqref{eq:delta} in $a-1$ variables. Put $\theta_v=(1,y_v)$.
For each $\alpha$ use the weights indexed by its tail
$(\alpha_2,\ldots,\alpha_a)$. Extracting $[\tau^{|\alpha|}]$
keeps only monomials of the same total degree as $z^\alpha$.
Among those, the tail determines the first exponent as well,
so the weights pick out the desired monomial. When $a=1$ the direction $(1)$ suffices.
\end{proof}

Figure~\ref{fig:paths} illustrates why \eqref{eq:lines} can use fewer
directions. Compare the powers of $z_2$ within a single row of the
triangle with those across different rows.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[chart]
  \node[mute] at (1.4,1.12) {all degrees below $s$};
  \foreach \x/\y/\lab in {1.4/.32/1,.6/-.58/z_1,2.2/-.58/z_2,
    -.2/-1.54/z_1^2,1.4/-1.54/z_1z_2,3/-1.54/z_2^2}{
    \node[plate,minimum width=14mm] at (\x,\y) {$\lab$};
  }
  \draw[flowarrow] (3.93,-.58)--(7.05,-.58);
  \node[align=center] at (5.48,.12) {fix the degree};
  \node at (5.48,-1.06) {$(z_1,z_2)=(1,y)$};
  \node[mute] at (10.11,1.12) {one degree at a time};
  \foreach \x/\y/\lab in {8.51/.32/1,8.51/-.58/1,10.11/-.58/y,
    8.51/-1.54/1,10.11/-1.54/y,11.71/-1.54/y^2}{
    \node[block,minimum width=14mm] at (\x,\y) {$\lab$};
  }
  \draw[dashed] (7.63,-2.05) rectangle (12.59,-1.06);
  \node at (1.4,-2.5) {$C_2(3)=6$ points};
  \node at (10.11,-2.5) {$H_2(3)=3$ directions};
\end{tikzpicture}
\caption{An illustration with $a=2$, $s=3$. The limit formula
distinguishes all six monomials on the left. For exact interpolation,
the coefficients of $1,\tau,\tau^2$ in $P(\tau,\tau y)$ select
the three rows. The same three directions $(1,y)$ suffice for each,
including the quadratic row enclosed by the dashed line.}
\label{fig:paths}
\end{figure}

\smallhead{Combining the counts}
Set $C_a(0)=0$ for $a\ge1$. Pascal's identity gives
$C_a(s+1)=C_a(s)+H_a(s+1)$. The increments $H_a(j)$ are
nondecreasing, so the sum of $b$ successive increments starting
after index $c$ is at least $C_a(b)$. Thus $C_a$ is superadditive and
\begin{equation}\label{eq:budget}
 \sum_{h\in\mathcal H} C_a(s_h)\le C_a(q).
\end{equation}
To treat conjugate pairs we also need
\begin{equation}\label{eq:directionbudget}
 2s H_a(s)\le C_a(2s).
\end{equation}
Indeed $H_1(j)=1$, and for $a\ge2$ the differences
$H_a(j+1)-H_a(j)=H_{a-1}(j+1)$ are nondecreasing.
Thus $H_a(s-i)+H_a(s+i+1)$ starts at a value at least $2H_a(s)$
for $i=0$ and cannot decrease as $i$ increases to $s-1$.
Summing these pairs gives \eqref{eq:directionbudget}.

\section{Counting products}\label{sec:count}

To finish Proposition~\ref{prop:induction} we share products across slices.
If an array has
slices $Y_x=\sum_\nu f_\nu(x)T_\nu$ with the same product tensors
$T_\nu$ on $G$ for every $x$ on $S$, choose $i_0\in S$ and write
$x=(y,b)$ with $b$ the index on $i_0$. Let $e_y$ be the product
of coordinate vectors on $S\setminus\{i_0\}$. Then
\begin{equation}\label{eq:bundle}
 Y=\sum_{y,\nu}
    \underbrace{\qquad e_y\qquad}_{y\text{ on }S\setminus\{i_0\}}
    \otimes
    \underbrace{\left(\sum_b f_\nu(y,b)e_{i_0,b}\right)}_{\text{one vector on }i_0}
    \otimes\underbrace{\qquad T_\nu\qquad}_{\text{shared on }G}.
\end{equation}
There are at most $\ell^{p-1}$ choices of $y$. The entire dependence
on $b$ fits into one vector. For $G=\varnothing$ the product on
$G$ is the scalar $1$, and the same convention applies to any
empty product of coordinate vectors.

\subsection{Complex border rank}\label{sec:border}

Take $\FF=\CC$. For each component $h$ choose the points
$(\xi_{hu})_{u\in U_h}$ and weights $A_{h,\alpha u}$ in
\eqref{eq:limit} with $s=s_h$. For a common $\tau\in\CC\setminus\{0\}$ set
\begin{equation}\label{eq:approx}
 Y_x(\tau)=
 \sum_h\sum_{u\in U_h}\left(\sum_{|\alpha|<s_h}
      w_{x,h,\alpha}\frac{A_{h,\alpha u}}{\tau^{|\alpha|}}\right)
      P_h(\tau\xi_{hu}).
\end{equation}
By \eqref{eq:jets} and \eqref{eq:limit}, $Y_x(\tau)$ tends entrywise
to $X_x$ as $\tau\to0$, so the total squared error tends to zero.
Each $(h,u)$ uses a single product on $G$. Thus \eqref{eq:bundle}
and \eqref{eq:budget} give
\begin{equation}\label{eq:bordercount}
 \br(X)\le\ell^{p-1}\sum_h |U_h|\le\ell^{p-1} C_a(q).
\end{equation}

\subsection{Exact sums over the original field}\label{sec:ordinary}

Each $P_h(\tau\theta)$ in \eqref{eq:lines} has degree at most $M=|G|$.
Over $\CC$, $M+1$ samples recover its coefficients. See
\cite[Theorem~8]{cjz} on interpolation in tensor degeneration.

Over $\RR$ we need the samples themselves to be real products,
even when the eigenvalues in \eqref{eq:poly} are nonreal.

\smallhead{Combining conjugates}
Consider real input. Complex conjugation sends each joint generalized
eigenspace to that for the conjugate tuple, since the $B_j$ are real.
These spaces have equal dimensions. If the tuple is real, then
$P_h(\tau\theta)$ is real at real $\tau$ and we can again use $M+1$ samples,
taking real parts of the scalar weights.

For a nonreal pair of common size $s$, the product polynomials are
$P=P_h$ and its coefficientwise conjugate $\overline P$.
Fix a slice $x$ and abbreviate the two scalar weights by
$w_\alpha=w_{x,h,\alpha}$ and $v_\alpha=w_{x,\overline h,\alpha}$.
Write $p_\alpha=[z^\alpha]P$ for the corresponding array on $G$.
Taking real parts entrywise gives
\begin{equation}\label{eq:pair}
 \Real\sum_{|\alpha|<s}
    (w_\alpha p_\alpha + v_\alpha\overline{p_\alpha})
 =\Real\sum_{|\alpha|<s}
    (w_\alpha+\overline{v_\alpha})p_\alpha .
\end{equation}
Indeed, conjugating the entire second summand preserves its real part.
We now have a single complex-linear combination of coefficients of $P$
before taking real parts. One interpolation per direction suffices,
regardless of any relation between the two weights. We will match
the first $s$ coefficients at $\ii$ while sampling products at real points.

Fix a direction $\theta$ and let $P$ denote the product polynomial
of a single component or the representative of a pair. Construct
a product $Q(Z)$ on $G$ and an expansion point $\beta$ as follows.
For complex input, or for a real tuple with real input, take
$Q(Z)=P(Z\theta)$ and $\beta=0$. For a nonreal pair over real input,
apply Lemma~\ref{lem:lift} to each coordinate of each factor of
$P(\tau\theta)$, take the product of the resulting factors, and set
$\beta=\ii$. Multiplication preserves the congruences, so in all cases
\[
 Q(\beta+\tau)\equiv P(\tau\theta)\pmod{\tau^s},\qquad
 \deg Q\le J=\begin{cases}
     (2s-1)M & \text{for a nonreal pair over $\RR$},\\
     M & \text{otherwise}.
    \end{cases}
\]
At the integers $0,\ldots,J$ the samples are products over the input
field. For their Lagrange polynomials $L_j$ and $0\le b<s$ we obtain
\begin{equation}\label{eq:ordinary}
 [\tau^b]P(\tau\theta)=\sum_{j=0}^J
       \bigl([\tau^b]L_j(\beta+\tau)\bigr)\,Q(j).
\end{equation}
Substitute into \eqref{eq:lines}, then apply the slice functional
from \eqref{eq:jets} or \eqref{eq:pair}. For real input the real
part acts only on the scalar multiplying each $Q(j)$. All samples
are shared across slices. This includes $M=0$, when one sample
per direction suffices.

\smallhead{Total cost}
A single component costs at most $(M+1)H_a(s)\le(M+1)C_a(s)$
samples. A pair costs at most
\[
 \big((2s-1)M+1\big)H_a(s)
 \le (M+1)(2s-1)H_a(s)\le (M+1)C_a(2s)
\]
by \eqref{eq:directionbudget}. The component sizes, with $2s$ for
each pair, sum to $q$. Superadditivity and \eqref{eq:bundle} give
\begin{equation}\label{eq:ordinarycount}
 R_{\FF}(X)\le(M+1)\ell^{p-1} C_a(q).
\end{equation}
Together with \eqref{eq:bordercount} this completes the commuting
case of Proposition~\ref{prop:induction}.

\subsection{Halving the ordinary count}\label{sec:half}

For $q\ge3$ we can replace $C_{q-1}(q)$ by $C_{q-2}(q)$ in the
ordinary bound at $k=q$. The saving is exactly a factor of two,
since Pascal's identity and symmetry give
\begin{equation}\label{eq:half}
 C_{q-2}(q)=\binom{2q-3}{q-1}=\tfrac12 D(q).
\end{equation}
At a commuting node we need a sharper estimate on conjugate pairs.

\begin{lemma}[Directions for a pair]\label{lem:pairdirections}
Let $a\ge2$ and $s\ge1$. If $2s\le a+3$, then
\[
 (2s-1)H_a(s)\le\tfrac32 H_a(2s).
\]
If $2s\le a+2$ and either $a\ge3$ or $s=1$, the factor $3/2$
can be replaced by $1$.
\end{lemma}
\begin{proof}
For $1\le j<a$ the ratio $H_a(j+1)/H_a(j)=(a+j-1)/j$ is at least
two. If $2s\le a$ we get $s$ doublings and $2^s\ge2s-1$.
If $2s>a$ and $s\ge7$, we still get at least $s-3$ doublings,
since $a\ge2s-3$. The remaining ratios are at least one, and
$2^{s-3}\ge2s-1$ by induction from $s=7$.
For $s\le6$, substitution of $a=2s-3,2s-2,2s-1$ in the binomial
formula, omitting $a<2$, gives the stated inequalities. In particular,
$s=a=2$ gives $3H_2(2)=6$ and $H_2(4)=4$, requiring the factor $3/2$.
\end{proof}

Say a tensor has \emph{cost} at most $c$ if its ordinary rank over
the input field is at most $(M+1)\ell^{p-1}c$. When every choice
commutes and $k\ge3$, use $a=k-1$. A single component costs
at most $H_a(s)$ and a pair at most $(2s-1)H_a(s)$.
As $H_a=C_{a-1}$ is superadditive, Lemma~\ref{lem:pairdirections}
bounds the total cost by $\tfrac32 C_{k-2}(q)$ if $q\le k+2$.
It gives $C_{k-2}(q)$ if $q\le k+1$ and either $k\ge4$ or $q=3$.
Indeed every pair has $2s\le q$. Over $\CC$ we count all components singly.

\begin{proposition}\label{prop:half}
Under the hypotheses of Proposition~\ref{prop:induction}, if $q\ge3$
and $k=q$ then $R_{\FF}(X)\le(M+1)\ell^{p-1}D(q)/2$.
\end{proposition}
\begin{proof}
First suppose $q\ge5$. Write $B_j=C_{q-j-1}(q)$ for $0\le j\le4$.
Then $2B_{j+1}\le B_j$ for $j<4$, by the doubling inequality
in Proposition~\ref{prop:induction}. Read Table~\ref{tab:branch}
from top to bottom. For $k=q-3,q-4$ the original costs $B_3,B_4$
suffice. At higher levels, either all choices commute or
Lemma~\ref{lem:split} gives two summands whose costs add.

\begin{table}[!ht]
\centering
\caption{Ordinary costs. The matrix size $q\ge5$ stays fixed as the bound
$k$ on $\dim W$ varies. The two split terms use $k-1$ and $k-2$,
respectively. Here $B_j=C_{q-j-1}(q)$ for $0\le j\le4$.
The last column covers both cases.}
\label{tab:branch}
\smallskip
\begin{tabular*}{.90\linewidth}{@{\extracolsep{\fill}}lccc@{}}
\toprule
Dimension bound $k$ & Commuting & Split & Cost bound\\
\midrule
$q-2$ & $3B_3/2$ & $B_3+B_4$ & $3B_3/2$\\
$q-1$ & $B_2$ & $3B_3/2+B_3$ & $5B_2/4$\\
$q$   & $B_1$ & $5B_2/4+3B_3/2$ & $B_1$\\
\bottomrule
\end{tabular*}
\end{table}

The final split costs at most $5B_2/4+3B_2/4=2B_2\le B_1=D(q)/2$.

For $q=4$, the bounds at $k=1,2$ are $1,4$ by
Proposition~\ref{prop:induction}. At $k=3$, commuting costs at most
$3H_2(4)/2=6$ and splitting at most $4+1$. At $k=4$, commuting
costs at most $H_3(4)=10$ and splitting at most $6+4$.

For $q=3$ at $k=3$, commuting costs at most $H_2(3)=3$.
Otherwise use the three summands of Lemma~\ref{lem:split}.
Each has $k=1$ and costs at most one.
\end{proof}

\begin{proof}[Conclusion of the proof of Proposition~\ref{prop:old}]
Complexify real input for the border bound. All required minors still
vanish. For ordinary rank keep the input field.

Section~\ref{sec:pivot} covers $q\le1$ and proves the $\ell^{d-1}$
bound. For $q\ge2$ take $k=q$ in Proposition~\ref{prop:induction}
by \eqref{eq:span}. Since $D(q)\le D(r)$, $p\le2r-2$ and $M+1=d-p+1\le d$,
restoring the original supports gives \eqref{eq:main}.

For \eqref{eq:order}, retain $D(r)$ at $r=2$. At $r\ge3$, use
Proposition~\ref{prop:half} if $q=r$. If $2\le q<r$, already
$D(q)\le C_{r-2}(r)=D(r)/2$ by monotonicity in both indices.
The factor $(d-p+1)\ell^{p-1}$ is nondecreasing for $1\le p\le d$
when $\ell\ge2$, because $d-p+1\le2(d-p)\le\ell(d-p)$ for $p<d$.
Substitute $t$ for $p$. If $d\ge2$ then $t\ge2$, so $d-t+1<d$
and $\ell^{t-1}D(r)\le K_\ell^*(r)$, with equality in the latter for
$d\ge2r-2$. Finally $D(r)\le4^{r-1}$ gives
$K_\ell^*(r)\le(4\ell^2)^{r-1}$.
\end{proof}

\end{document}